\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cs}{\C^{*}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\mldeg}{\operatorname{mldeg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\stirling}[2]{\genfrac\{\}{0pt}{}{#1}{#2}}

\title[The ML degree of no-three-way interaction models]{The maximum likelihood degree of no-three-way interaction models}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
We prove that for all $I,J,K\ge2$ the maximum likelihood degree of the no-three-way interaction model of $I\times J\times K$ contingency tables is
\[
(-1)^{(I-1)(J-1)}\int\beta(M_A)^K\,d\chi(A),
\]
an integral with respect to the Euler characteristic over the $I\times J$ matrices $A$ with nonzero entries modulo row and column scaling, where $\beta(M_A)$ is the beta invariant of the matroid of the columns of $[\Id_I\mid A]$. By a theorem of Clarke, Ho\c{s}ten, Kushnerchuk, and Oldekop, $\beta(M_A)$ is the maximum likelihood degree of the independence model scaled by $A$. Closed forms were previously known only when one variable is binary, and the formula recovers them. For fixed $I$ and $J$ the maximum likelihood degree is an exponential polynomial in $K$; the coefficient of its largest base $\binom{I+J-2}{I-1}$ is the maximum likelihood degree of the moduli space $X(I,I+J)$ of points in linearly general position, which counts solutions to the generalized scattering equations of Cachazo, Early, Guevara, and Mizera. The same argument for a generically scaled model expresses the degree of $\mathcal M_{I,J,K}$ as an Euler-characteristic integral of products of beta invariants, and the formula extends to tables with structural zeros under a connectivity condition on the pattern of zeros. We evaluate the integral for $3\times J$ matrices with $J\le7$, which gives the maximum likelihood degree of the $3\times J\times K$ model as an explicit exponential polynomial in $K$; for instance, the $3\times3\times3$ model has maximum likelihood degree $511$, and the $3\times7\times7$ model has maximum likelihood degree $2790121140243151$. The case $J=3$ is proved by fibering over a column; the cases $J=4,\dots,7$ are proved with computer assistance in exact arithmetic, for $J\ge5$ by a deletion recursion for the Euler characteristics of realization spaces of rank-three matroids. The same recursion in $\PP^3$ gives the $4\times4\times K$ models, the first in which all three variables can have more than three levels; for instance, the $4\times4\times4$ model has maximum likelihood degree $21353871$. As by-products, the maximum likelihood degree of $X(3,10)$ is $73015788960$, and that of $X(4,8)$ is $5211816$, confirming a numerical value of Agostini et al. Finally, relying in part on counts of critical points modulo primes, we compute, without proof, the weights for $3\times8$ and $4\times5$ matrices, which give maximum likelihood degrees $164920767258240$ for $X(3,11)$ and $350488832544$ for $X(4,9)$.
\end{abstract}

\maketitle

\section{Introduction}

The no-three-way interaction model for an $I\times J\times K$ contingency table consists of the distributions proportional to $a_{ij}b_{ik}c_{jk}$ and their limits: each pair of the three variables interacts, and there is no three-factor interaction~\cite{Birch,BFH}. Its maximum likelihood estimate has no closed form and is computed iteratively, for instance, by iterative proportional fitting~\cite{DemingStephan,Csiszar}. The algebraic complexity of the estimate is measured by the maximum likelihood degree: the number of complex critical points of the likelihood function on the model for generic data~\cite{Huh,AmendolaEtAl}. Only when one variable is binary is it known in closed form. Am\'endola et al.\ conjectured that the maximum likelihood degree of the $2\times2\times K$ model is $2^K-1$~\cite[Conj.~36]{AmendolaEtAl}, and Brysiewicz and Maraj proved this and gave a closed formula for every $2\times J\times K$ model by identifying it with a Lawrence lifting and expressing its maximum likelihood degree as an evaluation of a Tutte polynomial~\cite[Thm.~23, Cor.~32, Cor.~38]{BM}. They noted that the degree of the toric variety $\mathcal M_{3,3,3}$ is $2457$ and left the models with no binary variable to future work~\cite[Rem.~39]{BM}. In the binary case, the maximum likelihood estimate is also given by explicit determinants: for $2\times2\times K$ tables it is determined by a root of the determinant of a $2^K\times2^K$ matrix, which gives an elementary proof that the maximum likelihood degree is $2^K-1$, and for $2\times J\times K$ tables the likelihood equations form a multiparameter eigenvalue problem~\cite{Sivarajan}.

We give a formula for every $I\times J\times K$ model (Theorem~\ref{thm:main}):
\[
\mldeg(\mathcal M_{I,J,K})=(-1)^{(I-1)(J-1)}\int\beta(M_A)^K\,d\chi(A),
\]
where $A$ runs over the $I\times J$ matrices with nonzero entries modulo row and column scaling, $M_A$ is the matroid of the columns of $[\Id_I\mid A]$, $\beta$ is Crapo's beta invariant~\cite{Crapo}, and the integral is with respect to the Euler characteristic~\cite{Viro}. By a theorem of Clarke, Ho\c{s}ten, Kushnerchuk, and Oldekop~\cite{CHKO}, $\beta(M_A)$ is the maximum likelihood degree of the independence model of an $I\times J$ table scaled by $A$, so the maximum likelihood degree of the three-way model is a signed Euler-characteristic sum of the $K$-th powers of those of the scaled two-way models. For fixed $I$ and $J$ it is an exponential polynomial in $K$, whose bases are the beta invariants that occur and whose coefficients are Euler characteristics of matroid strata.

The proof applies Huh's theorem that the maximum likelihood degree of a smooth very affine variety is its signed Euler characteristic~\cite{Huh} to the model with its coordinate hyperplanes and the hyperplane $\sum p=0$ removed, together with the observation that for a fixed interaction $A$, the $K$ slices couple only through $\sum p=1$, so their Euler-characteristic contributions multiply. Theorem~\ref{thm:main} is stated for the model $X_T$ scaled by any tensor $T$, with $\beta(M_A)^K$ replaced by $\prod_k\beta(M_{T_k\circ A})$; for generic $T$ this gives the degree of the toric variety, and in particular an expression for the degree $2457$ of $\mathcal M_{3,3,3}$ (Corollary~\ref{cor:deg}). The formula recovers the result of Brysiewicz and Maraj (Corollary~\ref{cor:BM}): for $I=2$ the strata are indexed by set partitions of $[J]$, and the integral becomes a Stirling-number sum equivalent to their Tutte-polynomial evaluation. Since the model is symmetric in its three variables, the formula also yields an identity between integrals over matrices of different shapes (Corollary~\ref{cor:sym}). The formula extends to tables with structural zeros, under a connectivity condition on the pattern of zeros (Theorem~\ref{thm:zeros}); for a $3\times3\times K$ table with the cells $(1,1,k)$ empty, it gives $6\cdot5^K-11\cdot4^K+4\cdot3^K+2\cdot2^K-1$, assuming that the relevant point counts are polynomial.

Since $\beta(M_A)$ depends only on the matroid, the integral is a finite sum $\sum_sW_{I,J}(s)\,s^K$ whose coefficients, the weights $W_{I,J}(s)$, are Euler characteristics of unions of matroid strata, and $1\le s\le\binom{I+J-2}{I-1}$. For $I=2$ all the weights are known, by the result of Brysiewicz and Maraj. In general, the two ends of this range are governed by general results (Section~\ref{sec:general}). At the top, the weight of the largest base is, up to sign, the Euler characteristic of the moduli space $X(I,I+J)$ of points in linearly general position, whose likelihood equations are the scattering equations of Cachazo, Early, Guevara, and Mizera~\cite{CEGM,ABFKST}; hence the leading coefficient of the maximum likelihood degree in $K$ is the number of solutions of these equations (Proposition~\ref{prop:leading}). At the bottom, for each fixed $s$ the weight is an exponential polynomial in $I$ and $J$ given by a double sum of Stirling numbers, which we evaluate for $s\le2$ in every format (Proposition~\ref{prop:small}), and for $s=3$ with the help of the $3\times3$ case (Corollary~\ref{cor:W3}).

Between the two ends, we determine all the weights for $I=3$ and $J\le7$ (Section~\ref{sec:examples}), which gives the maximum likelihood degree of the $3\times J\times K$ model as an explicit exponential polynomial in $K$. For $3\times3$ matrices we fiber over the second column of $A$: the fibers are strata of arrangements of lines through pairs of at most five points in the plane, whose combinatorics depends only on which three of these points are collinear. This gives the maximum likelihood degree of every $3\times3\times K$ model (Proposition~\ref{prop:W33}); in particular the $3\times3\times3$ model has maximum likelihood degree $511$. For $3\times4$ matrices we fiber over the second column again, now with one more level of line arrangements: the Euler characteristics of the fibers are constant off $53$ rational curves in the plane of the second column and their $738$ intersection points, and evaluating them in exact arithmetic proves the formula for every $3\times4\times K$ model (Proposition~\ref{prop:W34}).

For $J\ge5$ we group the matrices by the matroid of the $J+3$ points, so that the weights become sums of Euler characteristics of the realization spaces $X(M)$ of rank-three matroids studied by Agostini, Brysiewicz, Fevola, K\"uhne, Sturmfels, and Telen~\cite{ABFKST}. A refinement of their deletion fibration (Lemma~\ref{lem:refined}) expresses $\chi(X(M))$ through matroids with fewer elements or smaller beta invariant whenever some element outside a projective frame lies on at most two lines of $M$, and the recursion ends at base cases: the Fano plane, the M\"obius--Kantor configuration, ten matroids on nine elements, and $151$ on ten. We compute the Euler characteristics of the base cases exactly from parametrizations of their realization spaces, over number fields where needed. This proves the formulas for the $3\times5\times K$, $3\times6\times K$, and $3\times7\times K$ models (Propositions~\ref{prop:W35}, \ref{prop:W36}, and~\ref{prop:W37}), with computer assistance in exact arithmetic. The leading coefficients give the maximum likelihood degrees $74570400$ of $X(3,9)$, previously computed numerically~\cite{ABFKST}, and $73015788960$ of $X(3,10)$. Counting points over finite fields gives an independent route, without proof, to the same values (Appendix~\ref{app:counts}): the counts for $3\times5$ matrices depend on $q$ modulo $3$, through configurations related to the M\"obius--Kantor configuration whose realization spaces are nodal curves with branches defined over $\mathbb Q(\sqrt{-3})$, and the Euler characteristic of every base case agrees with point counts of its realization space, some of which involve elliptic curves and modular forms with complex multiplication. Combined with Proposition~\ref{prop:small}, these weights give $W_{3,J}(s)$ for $s\le7$ and every $J$ (Section~\ref{sec:allJ}).

The deletion recursion extends to points in $\PP^3$ (Section~\ref{sec:four}), with one new feature: when three planes through a point $p$ meet pairwise only in $p$, the matroid does not determine whether they form a pencil, and an auxiliary plane turns this condition into an extension (Lemma~\ref{lem:pencil}). For the $4\times4\times K$ models the recursion needs $50$ base cases and gives all the weights $W_{4,4}$ (Proposition~\ref{prop:W44}); in particular $\mldeg(X(4,8))=5211816$, the value computed numerically by Agostini et al.~\cite[Sec.~6]{ABFKST}, and the last unknown term of the weight of base $4$ in every format (Corollary~\ref{cor:W4}). The same recursions, applied to eleven points in the plane and nine in $\PP^3$, give the weights for $3\times8$ and $4\times5$ matrices (Computations~\ref{comp:W38} and~\ref{comp:W45}). Most of their base cases are evaluated in exact arithmetic as before; for the remaining ones we apply Huh's theorem in reverse, counting modulo a prime the critical points of a generic master function on each realization space. The leading coefficients yield $\mldeg(X(3,11))=164920767258240$ and $\mldeg(X(4,9))=350488832544$, and Computation~\ref{comp:W45} determines the weights of base $5$ in every format up to a single term (Section~\ref{sec:small4}). These weights suggest the structural properties stated in Conjecture~\ref{conj:weights}.

The results are of three kinds, and we label them accordingly (Table~\ref{tab:status}). Theorems, propositions, lemmas, and corollaries are proved; the proofs of Propositions~\ref{prop:W34}, \ref{prop:W35}, \ref{prop:W36}, \ref{prop:W37}, and~\ref{prop:W44}, and of the results that depend on them, are computer-assisted, in exact arithmetic, and for these we also describe independent checks. Computations~\ref{comp:W38} and~\ref{comp:W45} rely on calculations that fall short of a proof; for each we identify the unproved steps and the checks the values pass. Conjecture~\ref{conj:weights} extrapolates from the computed weights. In addition, Example~\ref{ex:line} assumes that certain point counts are polynomial in $q$. Code that reproduces the computations in this paper is available at \url{https://github.com/shankarsivarajan/ntwi-ml-degree}.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{The main results.}\label{tab:status}
\begin{tabular}{llll}
\toprule
Result & Scope & Method & Status\\
\midrule
Theorem~\ref{thm:main} & all $I,J,K$, any scaling & Huh's theorem, slicing in $K$ & proved\\
Theorem~\ref{thm:zeros} & structural zeros with (C) & the same & proved\\
Corollaries~\ref{cor:deg}--\ref{cor:BM} & degree, symmetry, $I=2$ & Theorem~\ref{thm:main} & proved\\
Proposition~\ref{prop:leading} & largest base, all $I,J$ & principal $\mathcal A$-determinant & proved\\
Proposition~\ref{prop:small} & bases $s\le2$, all $I,J$ & equal rows and columns & proved\\
Proposition~\ref{prop:W33} & $3\times3\times K$ & fibering over a column & proved\\
Proposition~\ref{prop:W34} & $3\times4\times K$ & column recursion & proved, computer-assisted\\
Propositions~\ref{prop:W35}--\ref{prop:W37} & $3\times J\times K$, $J=5,6,7$ & deletion recursion for strata & proved, computer-assisted\\
Corollary~\ref{cor:W3} & base $3$, all $I,J$ & Cor.~\ref{cor:BM}, Props.~\ref{prop:small} and~\ref{prop:W33} & proved\\
Proposition~\ref{prop:W44} & $4\times4\times K$ & deletion recursion in $\PP^3$ & proved, computer-assisted\\
Corollary~\ref{cor:W4} & base $4$, all $I,J$ & Cor.~\ref{cor:BM}, Props.~\ref{prop:small}, \ref{prop:W33}, \ref{prop:W34}, \ref{prop:W44} & proved, computer-assisted\\
Computation~\ref{comp:W38} & $3\times8\times K$ & recursion, critical points mod $p$ & computational\\
Computation~\ref{comp:W45} & $4\times5\times K$ & recursion, critical points mod $p$ & computational\\
Conjecture~\ref{conj:weights} & all $I,J$ & computed weights & conjectural\\
\bottomrule
\end{tabular}
\end{table}

\section{Statement}\label{sec:statement}

Fix integers $I,J,K\ge2$. The no-three-way interaction model $\mathcal M_{I,J,K}$ is the toric variety $X\subseteq\PP^{IJK-1}$, the closure of the image of
\[
(a,b,c)\longmapsto\bigl(a_{ij}b_{ik}c_{jk}\bigr)_{1\le i\le I,\,1\le j\le J,\,1\le k\le K},\qquad (a,b,c)\in(\Cs)^{IJ}\times(\Cs)^{IK}\times(\Cs)^{JK}.
\]
More generally, for $T=(t_{ijk})\in(\Cs)^{IJK}$ let $X_T$ be the closure of the image of $(a,b,c)\mapsto(t_{ijk}a_{ij}b_{ik}c_{jk})$, the model scaled by $T$, so that $X=X_{\one}$, and write $T_k=(t_{ijk})_{i,j}$ for its slices. Let $\mathcal H\subseteq\PP^{IJK-1}$ be the union of the coordinate hyperplanes and the hyperplane $\sum_{ijk}p_{ijk}=0$. The maximum likelihood degree $\mldeg(X_T)$ is the number of complex critical points of the log-likelihood function $\sum_{ijk}u_{ijk}\log p_{ijk}-u_{+++}\log\sum_{ijk}p_{ijk}$, where $u_{+++}=\sum_{ijk}u_{ijk}$, on the smooth locus of $X_T\setminus\mathcal H$ for generic data $u$.

For an $I\times J$ matrix $A=(a_{ij})$ with nonzero entries, let $M_A$ be the matroid on $I+J$ elements represented by the columns of $[\Id_I\mid A]$, and let $\beta(M)$ be the beta invariant of Crapo~\cite{Crapo},
\[
\beta(M)=(-1)^{\rk M}\sum_{S\subseteq E}(-1)^{|S|}\rk S.
\]
The torus $G=\bigl((\Cs)^I\times(\Cs)^J\bigr)/\Cs$ acts freely on $(\Cs)^{I\times J}$ by row and column scaling, and $M_A$ is constant on orbits; the quotient is identified with the torus $T_{I,J}=(\Cs)^{(I-1)(J-1)}$ of matrices with $a_{1j}=a_{i1}=1$. The function $A\mapsto\beta(M_A)$ is constructible, since the matroid strata are defined by the vanishing and nonvanishing of minors, and $\beta(M_A)\ge1$, since $M_A$ is connected on $I+J\ge4$ elements: each column of $A$ has full support, so $e_1,\dots,e_I$ and any column of $A$ form a circuit, and $\beta$ of a connected matroid on at least two elements is positive~\cite{Crapo}.

For a constructible function $\varphi$ on a complex algebraic variety $Y$ that takes finitely many values, $\int_Y\varphi\,d\chi=\sum_t t\,\chi(\varphi^{-1}(t))$, where $\chi$ is the topological Euler characteristic~\cite{Viro}.

\begin{theorem}\label{thm:main}
For all $I,J,K\ge2$ and $T\in(\Cs)^{IJK}$,
\[
\mldeg(X_T)=(-1)^{(I-1)(J-1)}\int_{T_{I,J}}\prod_{k=1}^K\beta(M_{T_k\circ A})\,d\chi(A),
\]
where $\circ$ is the entrywise product. In particular,
\[
\mldeg(\mathcal M_{I,J,K})=(-1)^{(I-1)(J-1)}\int_{T_{I,J}}\beta(M_A)^K\,d\chi(A).
\]
\end{theorem}

When $T=\one$, $\beta(M_A)$ is the maximum likelihood degree of the independence model of an $I\times J$ table scaled by $A$~\cite[Thm.~1.3]{CHKO} (this also follows from Lemma~\ref{lem:slice} below and Huh's theorem), so the integrand is its $K$-th power. Grouping matrices by the value of $\beta$, Theorem~\ref{thm:main} reads
\[
\mldeg(\mathcal M_{I,J,K})=(-1)^{(I-1)(J-1)}\sum_{s\ge1}W_{I,J}(s)\,s^K,\qquad W_{I,J}(s)=\chi\bigl(\{A\in T_{I,J}:\beta(M_A)=s\}\bigr),
\]
an exponential polynomial in $K$ whose bases are the beta invariants that occur.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

We use two properties of the Euler characteristic of complex algebraic varieties: it is additive over finite partitions into locally closed subvarieties, and for a morphism $\pi\colon Y\to B$,
\begin{equation}\label{eq:fubini}
\chi(Y)=\int_B\chi\bigl(\pi^{-1}(x)\bigr)\,d\chi(x),
\end{equation}
where $x\mapsto\chi(\pi^{-1}(x))$ is constructible~\cite{Viro}. Viro's calculus uses the Euler characteristic with compact supports, which for complex algebraic varieties coincides with $\chi$ (see~\cite{CMS} and the references there). In particular $\chi$ is multiplicative on products, and $\chi(\Cs)=0$.

The proof proceeds in four steps. We first identify $X_T\setminus\mathcal H$ with a smooth hypersurface $V=\{f=1\}$ in a torus $T'$ (Lemma~\ref{lem:chart}) and apply Huh's theorem. Projecting $V$ onto $A\in T_{I,J}$ reduces $\chi(V)$ to the Euler characteristic of a level set $\{g_1+\dots+g_K=1\}$ of a sum of $K$ homogeneous functions, which factors into single-slice contributions (Lemmas~\ref{lem:H} and~\ref{lem:TS}); each slice then evaluates to a signed beta invariant via hyperplane arrangement complements (Lemmas~\ref{lem:arr} and~\ref{lem:slice}).

\begin{lemma}\label{lem:chart}
Let $d=(I-1)(J-1)+(I-1)K+JK$, let $T'=(\Cs)^d$ have coordinates $a_{ij}$ $(i,j\ge2)$, $b_{ik}$ $(i\ge2)$, and $c_{jk}$, and put $a_{1j}=a_{i1}=b_{1k}=1$. Then $X_T\setminus\mathcal H$ is isomorphic to the hypersurface
\[
V=\Bigl\{x\in T':f(x)=1\Bigr\},\qquad f=\sum_{k=1}^K\sum_{i,j}t_{ijk}a_{ij}b_{ik}c_{jk}=\sum_{k=1}^Kb_{\cdot k}^{\top}(T_k\circ A)\,c_{\cdot k},
\]
which is smooth of dimension $d-1$.
\end{lemma}

\begin{proof}
The map $\psi\colon T'\to(\Cs)^{IJK}$, $x\mapsto(t_{ijk}a_{ij}b_{ik}c_{jk})$, is injective with an inverse given by monomials on its image: with $q_{ijk}=p_{ijk}/t_{ijk}$, $c_{jk}=q_{1jk}$, $b_{ik}=q_{i1k}/q_{11k}$, and $a_{ij}=q_{ij1}q_{111}/(q_{i11}q_{1j1})$. Every $(a,b,c)$ in the full torus can be rescaled by $a_{ij}\mapsto a_{ij}\lambda_i\mu_j$, $b_{ik}\mapsto b_{ik}\lambda_i^{-1}\nu_k$, $c_{jk}\mapsto c_{jk}\mu_j^{-1}\nu_k^{-1}$, which preserves every product $a_{ij}b_{ik}c_{jk}$, so as to satisfy $a_{1j}=a_{i1}=b_{1k}=1$. Hence $\psi(T')$ is the image of the full torus, a translate of a closed subtorus of $(\Cs)^{IJK}$ that is stable under scaling (by scaling $c$); it is therefore $\widehat X_T\cap(\Cs)^{IJK}$, where $\widehat X_T\subseteq\C^{IJK}$ is the affine cone over $X_T$, and $\psi$ is an isomorphism onto it. A point of $X_T\setminus\mathcal H$ has a unique representative $p$ in this cone with $\sum p=1$, and $\sum\psi(x)=f(x)$. The function $f$ is homogeneous of degree one under $c\mapsto\lambda c$, so $\sum_{jk}c_{jk}\partial f/\partial c_{jk}=f=1$ on $V$, and $df\neq0$ there.
\end{proof}

By Lemma~\ref{lem:chart}, $X_T\setminus\mathcal H\cong V$ is smooth, so it coincides with the set $(X_T)_{\mathrm{reg}}\setminus\mathcal H$ on which critical points are counted, and through the coordinates $p$ it is a closed subvariety of $(\Cs)^{IJK}$, namely the torus coset $\widehat X_T\cap(\Cs)^{IJK}$ intersected with $\{\sum p=1\}$. On $V$ the term $u_{+++}\log\sum p$ vanishes, and since the log-likelihood is invariant under scaling $p$, its critical points on $X_T\setminus\mathcal H$ correspond to the critical points on $V$ of the master function $\prod p_{ijk}^{u_{ijk}}$. By Huh's theorem~\cite[Thm.~1]{Huh} (see also~\cite[Thm.~2.3]{CHKO} for this form), for generic $u$
\begin{equation}\label{eq:huh}
\mldeg(X_T)=(-1)^{d-1}\chi(V).
\end{equation}

\begin{lemma}\label{lem:H}
For $m\ge1$ let $H_m=\{v\in(\Cs)^m:v_1+\dots+v_m=1\}$. Then $\chi(H_m)=(-1)^{m-1}$.
\end{lemma}

\begin{proof}
For $m=1$, $H_1$ is a point. For $m\ge2$ project to $v_m$. Over $v_m\in\Cs\setminus\{1\}$ the fiber is $\{v'\in(\Cs)^{m-1}:\sum v'=1-v_m\}\cong H_{m-1}$, and $(v',v_m)\mapsto(v'/(1-v_m),v_m)$ trivializes this family over $\C\setminus\{0,1\}$. Over $v_m=1$ the fiber $\{v'\in(\Cs)^{m-1}:\sum v'=0\}$ is empty for $m=2$ and isomorphic to $\Cs\times H_{m-2}$ for $m\ge3$, by $v'\mapsto(v'_{m-1},-(v'_1,\dots,v'_{m-2})/v'_{m-1})$, so its Euler characteristic is $0$. Hence $\chi(H_m)=\chi(\C\setminus\{0,1\})\chi(H_{m-1})=-\chi(H_{m-1})$.
\end{proof}

\begin{lemma}\label{lem:TS}
For $k=1,\dots,K$ let $Y_k$ be a variety with an algebraic $\Cs$-action and $g_k\colon Y_k\to\C$ a regular function with $g_k(\lambda\cdot y)=\lambda g_k(y)$. Put $z_k=\chi(g_k^{-1}(0))$ and $e_k=\chi(g_k^{-1}(1))$. Then $z_k=\chi(Y_k)$ and
\[
\chi\Bigl(\Bigl\{y\in\prod_kY_k:\sum_kg_k(y_k)=1\Bigr\}\Bigr)=\prod_kz_k-\prod_k(z_k-e_k).
\]
\end{lemma}

\begin{proof}
The map $y\mapsto(g_k(y),g_k(y)^{-1}\cdot y)$ is an isomorphism $Y_k\setminus g_k^{-1}(0)\to\Cs\times g_k^{-1}(1)$, so $\chi(Y_k)=z_k$. Partition the set on the left by $P=\{k:g_k(y_k)\neq0\}$, which is nonempty. The part with a given $P$ is isomorphic to $\prod_{k\notin P}g_k^{-1}(0)\times\prod_{k\in P}g_k^{-1}(1)\times H_{|P|}$, by $y\mapsto\bigl((y_k)_{k\notin P},(g_k(y_k)^{-1}\cdot y_k)_{k\in P},(g_k(y_k))_{k\in P}\bigr)$, with inverse $(y',w,v)\mapsto y$, where $y_k=y'_k$ for $k\notin P$ and $y_k=v_k\cdot w_k$ for $k\in P$. By Lemma~\ref{lem:H} the left side is
\[
\sum_{\emptyset\neq P\subseteq[K]}(-1)^{|P|-1}\prod_{k\notin P}z_k\prod_{k\in P}e_k=\prod_kz_k-\prod_k(z_k-e_k).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:arr}
Let $v_1,\dots,v_n\in\C^r$ span $\C^r$, let $M$ be their matroid, and let $U_M\subseteq\PP^{r-1}$ be the complement of the hyperplanes $\{x:v_e\cdot x=0\}$. Then $\chi(U_M)=(-1)^{r-1}\beta(M)$.
\end{lemma}

\begin{proof}
We use the following properties of $\beta$~\cite{Crapo}: $\beta(M)=\beta(M\setminus e)+\beta(M/e)$ if $e$ is neither a loop nor a coloop; $\beta(M)=0$ if $M$ has a loop, or a coloop and at least two elements; and $\beta(M)=1$ if $M$ is loopless of rank one. If $M$ has a loop, $U_M$ is empty. If $r=1$ and $M$ is loopless, $U_M=\PP^0$ is a point. For $r\ge2$, induct on $n$, for all ranks simultaneously. If every element is a coloop, $U_M\cong(\Cs)^{r-1}$ and $\beta(M)=0$. Otherwise choose $e$ neither a loop nor a coloop; then $M\setminus e$ has rank $r$ and $M/e$ has rank $r-1\ge1$. Moreover, $U_{M\setminus e}$ is the disjoint union of $U_M$ and the complement in the hyperplane $H_e\cong\PP^{r-2}$ of the traces of the remaining hyperplanes, which is $U_{M/e}$, since the trace of $\{v_f\cdot x=0\}$ on $H_e$ is defined by the image of $v_f$ in $\C^r/\langle v_e\rangle$. Hence $\chi(U_M)=\chi(U_{M\setminus e})-\chi(U_{M/e})=(-1)^{r-1}\bigl(\beta(M\setminus e)+\beta(M/e)\bigr)$.
\end{proof}

\begin{lemma}\label{lem:slice}
For an $I\times J$ matrix $A$ with nonzero entries let $Y=\{y\in(\Cs)^I:y_1=1\}\times(\Cs)^J$ and $g(y,\gamma)=y^\top A\gamma$. Then $\chi(g^{-1}(1))=(-1)^{I+J}\beta(M_A)$.
\end{lemma}

\begin{proof}
Project $g^{-1}(1)$ to $y$ and put $w=A^\top y$. If $Z=\{j:w_j=0\}$, the fiber is $\{\gamma\in(\Cs)^J:\sum_{j\notin Z}w_j\gamma_j=1\}$, which is isomorphic to $(\Cs)^{Z}\times H_{J-|Z|}$ by $\gamma_j\mapsto w_j\gamma_j$ for $j\notin Z$ and the identity on $\gamma_j$ for $j\in Z$ when $Z\neq[J]$, and is empty when $Z=[J]$. Its Euler characteristic is $(-1)^{J-1}$ if $Z=\emptyset$ and $0$ otherwise, and it is constant on the locally closed sets of $y$ with a given $Z$. By~\eqref{eq:fubini}, $\chi(g^{-1}(1))=(-1)^{J-1}\chi(U_A)$, where
\[
U_A=\{y\in(\Cs)^I:y_1=1,\ (A^\top y)_j\neq0\text{ for all }j\}
\]
is the complement in $\PP^{I-1}$ of the hyperplanes whose normal vectors are the columns of $[\Id_I\mid A]$. By Lemma~\ref{lem:arr}, $\chi(U_A)=(-1)^{I-1}\beta(M_A)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Project $V$ to $A\in T_{I,J}$. The fiber over $A$ is $\{(b,c):\sum_kg_k(b_{\cdot k},c_{\cdot k})=1\}$, where $g_k$ is the function of Lemma~\ref{lem:slice} for the matrix $T_k\circ A$ on $Y_k=Y$, with $\Cs$ acting on the $\gamma$ factor. Since $Y$ is a torus of positive dimension, $z_k=\chi(Y)=0$, and Lemmas~\ref{lem:TS} and~\ref{lem:slice} give the fiber Euler characteristic
\[
-\prod_k\bigl(-e_k\bigr)=-(-1)^{(I+J-1)K}\prod_k\beta(M_{T_k\circ A}).
\]
By~\eqref{eq:fubini} and~\eqref{eq:huh},
\[
\mldeg(X_T)=(-1)^{d}(-1)^{(I+J-1)K}\int_{T_{I,J}}\prod_k\beta(M_{T_k\circ A})\,d\chi(A),
\]
and $d+(I+J-1)K=(I-1)(J-1)+2(I+J-1)K\equiv(I-1)(J-1)\pmod 2$.
\end{proof}

\section{Structural zeros}\label{sec:zeros}

In an incomplete contingency table some cells are empty by design, and the log-linear model is restricted to the remaining cells~\cite[Ch.~5]{BFH}. For two-way tables these are the quasi-independence models; Coons and Sullivant characterized those with maximum likelihood degree one~\cite{CoonsSullivant}. For the no-three-way interaction model with one binary variable and the same structural zeros in both of its levels, Brysiewicz and Maraj expressed the maximum likelihood degree as an evaluation of a Tutte polynomial~\cite[Cor.~41]{BM}. Theorem~\ref{thm:main} extends to arbitrary patterns of structural zeros, subject to a connectivity condition.

Let $Z\subseteq[I]\times[J]\times[K]$ be a set of cells and $C$ its complement. For $T\in(\Cs)^C$ let $X^Z_T\subseteq\PP^{|C|-1}$ be the closure of the image of
\[
(a,b,c)\longmapsto\bigl(t_{ijk}a_{ij}b_{ik}c_{jk}\bigr)_{(i,j,k)\in C},
\]
where $a$ runs over the coordinates $a_{ij}$ with $(i,j,k)\in C$ for some $k$, and $b$ and $c$ likewise. The maximum likelihood degree $\mldeg(X^Z_T)$ is defined as in Section~\ref{sec:statement}, with the coordinate hyperplanes and the hyperplane $\sum_{c\in C}p_c=0$ of $\PP^{|C|-1}$ removed. Extend $T$ by $t_{ijk}=0$ for $(i,j,k)\in Z$, so that its slices $T_k$ are $I\times J$ matrices that may have zero entries. For each $k$ let $\Gamma_k$ be the bipartite graph on the vertex set $[I]\sqcup[J]$ with an edge $\{i,j\}$ when $t_{ijk}\ne0$, and let $S\subseteq[I]\times[J]$ be the set of pairs that are edges of some $\Gamma_k$. We assume:
\begin{itemize}
\item[(C)] every $\Gamma_k$ is connected, and the graph on $[K]$ is itself connected, where $k$ and $l$ are adjacent when the graph with edge set $\Gamma_k\cap\Gamma_l$ on all of $[I]\sqcup[J]$ is connected.
\end{itemize}
For instance, (C) holds when every $\Gamma_k$ is connected and either the zeros are the same in every slice or some slice has no zeros.

The torus $(\Cs)^I\times(\Cs)^J$ of row and column scalings acts on $(\Cs)^S$, the matrices supported on $S$, with a one-dimensional stabilizer, since the bipartite graph with edge set $S$ is connected. Fix a spanning tree $\tau\subseteq S$ of this graph. Every orbit meets the set of matrices with $a_{ij}=1$ for $(i,j)\in\tau$ in exactly one point, and we identify the quotient with this torus $T_S\cong(\Cs)^{|S|-I-J+1}$. For $Z=\emptyset$ and $\tau$ the first row and column, $T_S=T_{I,J}$. As before, $M_{T_k\circ A}$ is the matroid of the columns of $[\Id_I\mid T_k\circ A]$, and $A\mapsto\prod_k\beta(M_{T_k\circ A})$ is constructible on $T_S$.

\begin{theorem}\label{thm:zeros}
Under condition~\textup{(C)},
\[
\mldeg(X^Z_T)=(-1)^{|S|-I-J+1}\int_{T_S}\prod_{k=1}^K\beta(M_{T_k\circ A})\,d\chi(A).
\]
\end{theorem}

\begin{proof}
Let $T'$ be the torus with coordinates $a_{ij}$ for $(i,j)\in S\setminus\tau$, $b_{ik}$ for $i\ge2$, and $c_{jk}$ for all $j,k$; put $a_{ij}=1$ for $(i,j)\in\tau$ and $b_{1k}=1$. By (C), every $b_{ik}$ and $c_{jk}$ occurs in some coordinate of the parametrization, since $\Gamma_k$ is connected and so has no isolated vertex. We show that $\psi\colon T'\to(\Cs)^C$, $x\mapsto(t_{ijk}a_{ij}b_{ik}c_{jk})$, is injective. Suppose $\psi(x)=\psi(x')$, and put $\xi_{ij}=a'_{ij}/a_{ij}$, $\eta_{ik}=b'_{ik}/b_{ik}$, $\zeta_{jk}=c'_{jk}/c_{jk}$, so that $\xi_{ij}\eta_{ik}\zeta_{jk}=1$ for $(i,j,k)\in C$, $\xi=1$ on $\tau$, and $\eta_{1k}=1$. For fixed $k$, $\xi_{ij}=\lambda^{(k)}_i\mu^{(k)}_j$ on the edges of $\Gamma_k$, with $\lambda^{(k)}_i=\eta_{ik}^{-1}$ and $\mu^{(k)}_j=\zeta_{jk}^{-1}$. Since $\Gamma_k$ is connected and contains every vertex, the restriction of $\xi$ to its edges determines $(\lambda^{(k)},\mu^{(k)})$ up to $(s\lambda^{(k)},s^{-1}\mu^{(k)})$ with $s\in\Cs$. If $k$ and $l$ are adjacent in the graph of (C), the same argument on $\Gamma_k\cap\Gamma_l$ shows that $(\lambda^{(l)},\mu^{(l)})=(s\lambda^{(k)},s^{-1}\mu^{(k)})$ for some $s$. By the connectivity in (C) there is therefore a single pair $(\lambda,\mu)$ with $\xi_{ij}=\lambda_i\mu_j$ for all $(i,j)\in S$. Since $\xi=1$ on the spanning tree $\tau$, $\lambda$ and $\mu^{-1}$ are constant and $\xi=1$. Then $\eta_{ik}\zeta_{jk}=1$ on the edges of each $\Gamma_k$, so by connectivity $\eta_{ik}=\nu_k$ and $\zeta_{jk}=\nu_k^{-1}$, and $\eta_{1k}=1$ gives $\nu_k=1$. Hence $x=x'$.

The map $\psi$ is the composition of a homomorphism of tori with translation by $T$; a homomorphism of complex algebraic tori that is injective on points has trivial kernel, so it is an isomorphism onto a closed subtorus. Every $(a,b,c)$ can be rescaled by $a_{ij}\mapsto a_{ij}\lambda_i\mu_j$, $b_{ik}\mapsto b_{ik}\lambda_i^{-1}\nu_k$, $c_{jk}\mapsto c_{jk}\mu_j^{-1}\nu_k^{-1}$, which preserves the coordinates of the parametrization, so as to satisfy $a=1$ on $\tau$ and $b_{1k}=1$. The proof of Lemma~\ref{lem:chart} then applies verbatim: $X^Z_T\setminus\mathcal H$ is isomorphic to the smooth hypersurface $V=\{f=1\}$ in $T'$, where
\[
f=\sum_{k=1}^Kb_{\cdot k}^\top(T_k\circ A)\,c_{\cdot k},
\]
of dimension $d-1$ with $d=|S|-I-J+1+(I-1)K+JK$, and~\eqref{eq:huh} holds with $X_T$ replaced by $X^Z_T$.

The proof of Lemma~\ref{lem:slice} uses only that the columns of $[\Id_I\mid A]$ span $\C^I$, so it holds for every $I\times J$ matrix $A$, with $M_A$ the matroid of these columns. Projecting $V$ to $A\in T_S$, the fiber over $A$ is $\{(b,c):\sum_kg_k(b_{\cdot k},c_{\cdot k})=1\}$, with $g_k$ the function of Lemma~\ref{lem:slice} for $T_k\circ A$. As in the proof of Theorem~\ref{thm:main}, Lemmas~\ref{lem:TS} and~\ref{lem:slice} give the fiber Euler characteristic $-(-1)^{(I+J-1)K}\prod_k\beta(M_{T_k\circ A})$, and by~\eqref{eq:fubini} and~\eqref{eq:huh},
\[
\mldeg(X^Z_T)=(-1)^{d+(I+J-1)K}\int_{T_S}\prod_k\beta(M_{T_k\circ A})\,d\chi(A),
\]
with $d+(I+J-1)K\equiv|S|-I-J+1\pmod2$.
\end{proof}

Condition (C) cannot be omitted. For positive $T$ the maximum likelihood degree of $X^Z_T$ is positive: for positive data the log-likelihood tends to $-\infty$ at the boundary of the closure in the probability simplex of the positive part of $X^Z_T$, so it attains a maximum, and hence has a critical point, in the interior. On the other hand, let $I=J=3$ and $K=2$. For $Z=\{(1,2,1),(1,3,1),(2,1,1),(3,1,1)\}$ the graph $\Gamma_1$ is disconnected, so every $M_{T_1\circ A}$ is disconnected and has $\beta=0$, and the integral vanishes. For $Z=\{(1,1,1),(1,2,1),(2,3,2),(3,3,2)\}$ both graphs are connected but $\Gamma_1\cap\Gamma_2$ is not, and the integral vanishes again: the entry $a_{13}$ is the only nonzero entry of the first row of $T_1\circ A$ and of the third column of $T_2\circ A$, so scaling it alone is a row scaling of $T_1\circ A$ and a column scaling of $T_2\circ A$, which preserves both matroids; with a spanning tree $\tau$ avoiding $(1,3)$, this is a free action of $\Cs$ on $T_S$ preserving the integrand, and every level set of the integrand has Euler characteristic $0$.

\begin{example}\label{ex:line}
Let $I=J=3$ and $Z=\{(1,1,k):k\in[K]\}$, a line of structural zeros, with $T=\one$ on $C$. Then (C) holds, $S$ consists of the pairs other than $(1,1)$, and $T_S$ is three-dimensional; with $\tau=\{(1,2),(1,3),(2,1),(3,1),(2,2)\}$,
\[
A=\begin{pmatrix}0&1&1\\1&1&y\\1&x&z\end{pmatrix},\qquad (x,y,z)\in(\Cs)^3,
\]
and the integrand is $\beta(M_A)^K$. Let $W'(s)$ be the Euler characteristic of the set of such $A$ with $\beta(M_A)=s$. For each $s$, the number of points over $\mathbb F_q$ of this set, with $\beta$ computed over $\mathbb F_q$, agrees with
\[
1,\quad 2q-4,\quad 4q-8,\quad 6q^2-29q+34,\quad (q-2)(q-3)(q-4)
\]
for $s=1,\dots,5$ and every prime $5\le q\le23$, and no other values occur. If these counts are polynomial for all large fields, a theorem of Katz~\cite[Thm.~6.1.2.3; see Thm.~2.1.8]{HRV} gives $W'=(1,-2,-4,11,-6)$, and Theorem~\ref{thm:zeros} gives
\[
\mldeg(X^Z_{\one})=6\cdot5^K-11\cdot4^K+4\cdot3^K+2\cdot2^K-1,
\]
which is $17$, $169$, $1289$, and $8521$ for $K=2,3,4,5$. For $K=2$ the model is the Lawrence lifting of the quasi-independence model of the complete bipartite graph $K_{3,3}$ with one edge removed, and $17$ agrees with~\cite[Cor.~41]{BM}.
\end{example}

\section{Consequences}\label{sec:consequences}

\begin{corollary}[Degree]\label{cor:deg}
For generic $T\in(\Cs)^{IJK}$,
\[
\deg(\mathcal M_{I,J,K})=(-1)^{(I-1)(J-1)}\int_{T_{I,J}}\prod_{k=1}^K\beta(M_{T_k\circ A})\,d\chi(A).
\]
\end{corollary}

\begin{proof}
For a generic scaling the maximum likelihood degree of a toric variety equals its degree~\cite[Cor.~8]{AmendolaEtAl}; apply Theorem~\ref{thm:main}.
\end{proof}

Brysiewicz and Maraj noted that they have no combinatorial interpretation of the degree $2457$ of $\mathcal M_{3,3,3}$~\cite[Rem.~39]{BM}; Corollary~\ref{cor:deg} expresses it as an Euler-characteristic integral of products of beta invariants over the common refinement of the matroid stratifications of the matrices $T_k\circ A$. For example, for $I=J=2$ write $A$ in terms of $\psi=a_{22}$ and let $\rho_k=t_{11k}t_{22k}/(t_{12k}t_{21k})$ be the odds ratio of $T_k$. Then $\beta(M_{T_k\circ A})=2$ unless $\psi\rho_k=1$, where it is $1$. For generic $T$ the $\rho_k$ are distinct, the stratum $\Cs\setminus\{\rho_1^{-1},\dots,\rho_K^{-1}\}$ has Euler characteristic $-K$, and the integral is $-K\,2^K+K\,2^{K-1}=-K\,2^{K-1}$, so $\deg(\mathcal M_{2,2,K})=K\,2^{K-1}$~\cite[Prop.~34]{AmendolaEtAl}.

\begin{corollary}[Symmetry]\label{cor:sym}
For all $I,J,K\ge2$,
\[
(-1)^{(I-1)(J-1)}\int_{(\Cs)^{(I-1)(J-1)}}\beta(M_A)^K\,d\chi(A)=(-1)^{(I-1)(K-1)}\int_{(\Cs)^{(I-1)(K-1)}}\beta(M_B)^J\,d\chi(B),
\]
where $A$ ranges over $I\times J$ and $B$ over $I\times K$ matrices with first row and column equal to $1$.
\end{corollary}

\begin{proof}
Both sides equal $\mldeg(\mathcal M_{I,J,K})$, by Theorem~\ref{thm:main} applied to $\mathcal M_{I,J,K}$ and to the isomorphic model $\mathcal M_{I,K,J}$.
\end{proof}

The symmetry in $I$ and $J$ is visible directly: the matrix $[-A^\top\mid\Id_J]$ represents the dual of $M_A$ with the same labels, and after scaling the first block by $-1$ and exchanging the two blocks it becomes $[\Id_J\mid A^\top]$, which represents $M_{A^\top}$; transposition maps the $I\times J$ chart onto the $J\times I$ chart, and $\beta(M^*)=\beta(M)$ for matroids on at least two elements~\cite{Crapo}. The symmetry between $J$ and $K$ is not apparent from the integral.

\begin{corollary}[{Brysiewicz and Maraj~\cite[Cor.~32 and Cor.~38]{BM}, in an equivalent form}]\label{cor:BM}
\[
\mldeg(\mathcal M_{2,J,K})=(-1)^{J-1}\sum_{m=1}^{J}(-1)^{m-1}(m-1)!\,\stirling{J}{m}\,m^K,
\]
where $\stirling{J}{m}$ is a Stirling number of the second kind.
\end{corollary}

\begin{proof}
For $I=2$, $A$ is determined by $x_j=a_{2j}$ with $x_1=1$, and $M_A$ consists of the points $[1:0]$, $[0:1]$, and $[1:x_j]$ of $\PP^1$. If the $x_j$ take $m$ distinct values, $M_A$ is a rank-$2$ matroid whose simplification is the uniform matroid on $m+2$ elements, so $\beta(M_A)=m$ (deleting a parallel element in a loopless matroid leaves $\beta$ unchanged, since contraction produces a loop). The matrices inducing a given partition of $[J]$ into $m$ blocks are parametrized by the values of the $m-1$ blocks not containing $1$: distinct points of $\C\setminus\{0,1\}$, whose configuration space has Euler characteristic $(-1)(-2)\cdots(-(m-1))$. There are $\stirling{J}{m}$ partitions, and the sign is $(-1)^{(2-1)(J-1)}$.
\end{proof}

\section{The weights in general}\label{sec:general}

By Theorem~\ref{thm:main}, for fixed $I$ and $J$ the maximum likelihood degree is determined by the weights $W_{I,J}(s)$, which vanish unless $1\le s\le\binom{I+J-2}{I-1}$ (Section~\ref{sec:statement} and Proposition~\ref{prop:leading}). For $I=2$ they are all known, by Corollary~\ref{cor:BM}. In general we determine the weights at the two ends of this range: the largest base in Section~\ref{sec:leading} and the small bases in Section~\ref{sec:small}. The weights in between are determined for $I=3$ and $J\le7$ in Section~\ref{sec:examples}, and for $I=J=4$ in Section~\ref{sec:four}; Computations~\ref{comp:W38} and~\ref{comp:W45} give them for $3\times8$ and $4\times5$ matrices.

\subsection{The largest base}\label{sec:leading}
The leading coefficient is an Euler characteristic that appears in the theory of generalized scattering amplitudes. Let $X(I,n)$ be the moduli space of $n$ points in linearly general position in $\PP^{I-1}$, the quotient by $(\Cs)^n$ of the open subset of the Grassmannian $\mathrm{Gr}(I,n)$ where all Pl\"ucker coordinates are nonzero~\cite{CEGM}. It is a smooth very affine variety of dimension $(I-1)(n-I-1)$.

\begin{proposition}\label{prop:leading}
For every $A\in T_{I,J}$, $\beta(M_A)\le\binom{I+J-2}{I-1}$, with equality if and only if every minor of $A$ is nonzero, and the set of such $A$ is isomorphic to $X(I,I+J)$. Consequently, as $K\to\infty$,
\[
\mldeg(\mathcal M_{I,J,K})=\mldeg\bigl(X(I,I+J)\bigr)\binom{I+J-2}{I-1}^{K}+O\Bigl(\Bigl(\binom{I+J-2}{I-1}-1\Bigr)^{K}\Bigr).
\]
\end{proposition}

\begin{proof}
By~\cite[Thm.~1.3]{CHKO}, $\beta(M_A)$ is the maximum likelihood degree of the independence model of an $I\times J$ table scaled by $A$, whose degree is $\binom{I+J-2}{I-1}$. By~\cite[Thm.~2]{AmendolaEtAl} the maximum likelihood degree is smaller than the degree exactly when the scaling is a zero of the principal $\mathcal A$-determinant, which for $\PP^{I-1}\times\PP^{J-1}$ is the product of all minors of the scaling matrix~\cite[Prop.~2.1]{CHKO}. A point of $\mathrm{Gr}(I,I+J)$ with all Pl\"ucker coordinates nonzero is the row space of a unique matrix $[\Id_I\mid A]$, whose maximal minors are, up to sign, the minors of $A$; scaling the columns of $[\Id_I\mid A]$ and then restoring the identity block by scaling rows acts on $A$ by row and column scaling. Hence the set of $A\in T_{I,J}$ with all minors nonzero is $X(I,I+J)$, and its Euler characteristic is the coefficient of the largest base in Theorem~\ref{thm:main}. Since $\dim X(I,I+J)=(I-1)(J-1)$, Huh's theorem gives $(-1)^{(I-1)(J-1)}\chi(X(I,I+J))=\mldeg(X(I,I+J))$. The other bases in Theorem~\ref{thm:main} are integers smaller than $\binom{I+J-2}{I-1}$, which gives the error term.
\end{proof}

The leading coefficient $\mldeg(X(I,I+J))$ is positive in every case in which it is known. For $I=2$, $X(2,J+2)$ is the moduli space $\mathcal M_{0,J+2}$ of $J+2$ points on the line, whose maximum likelihood degree is $(J-1)!$, the top term of Corollary~\ref{cor:BM}. For $I=3$, the maximum likelihood degrees of $X(3,n)$ for $n=5,\dots,9$ are $2$, $26$, $1272$, $188112$, and $74570400$~\cite{CEGM,ABFKST}; they are the numbers of solutions of the scattering equations on $X(3,n)$. They are the weights $W_{3,J}\bigl(\binom{J+1}2\bigr)$ for $J=2,\dots,6$ (Tables~\ref{tab:weights} and~\ref{tab:weights36}); the value for $n=9$, computed numerically in~\cite{ABFKST}, is proved by Proposition~\ref{prop:W36}, and Proposition~\ref{prop:W37} gives $\mldeg(X(3,10))=73015788960$. In particular, a closed formula for the maximum likelihood degree of the $3\times J\times K$ model would give one for the Euler characteristic of $X(3,J+3)$. The duality $X(I,n)\cong X(n-I,n)$~\cite{CEGM} identifies $X(I,I+J)$ with $X(J,I+J)$, in accordance with the symmetry of the model in $I$ and $J$; the first case not covered by $I\le3$ is the self-dual $X(4,8)$, which governs the $4\times4\times K$ models and whose maximum likelihood degree was computed numerically to be $5211816$, with a certified lower bound of $5211598$~\cite[Sec.~6]{ABFKST}; Proposition~\ref{prop:W44} shows that it is $5211816$. Beyond these proved values, Computations~\ref{comp:W38} and~\ref{comp:W45} give $\mldeg(X(3,11))=164920767258240$ and $\mldeg(X(4,9))=350488832544$.

\subsection{Small bases}\label{sec:small}

At the other end, the weights at small~$s$ are given for all $I$ and~$J$ by a double sum of Stirling numbers.

Write $T_{I,m}^\circ\subseteq T_{I,m}$ for the matrices with pairwise distinct columns, and $T_{\ell,m}^{\circ\circ}\subseteq T_{\ell,m}$ for those with pairwise distinct rows and pairwise distinct columns; set
\[
U_{\ell,m}(s)=\chi\bigl(\{A\in T_{\ell,m}^{\circ\circ}:\beta(M_A)=s\}\bigr),
\]
and note that $U_{1,1}(s)$ is $1$ for $s=1$ and $0$ otherwise, and $U_{1,m}=U_{\ell,1}=0$ for $\ell,m\ge2$.

\begin{proposition}\label{prop:small}
For all $I,J\ge2$ and $s\ge1$,
\begin{equation}\label{eq:double_stirling}
W_{I,J}(s)=\sum_{\ell=1}^{s}\sum_{m=1}^{s}\stirling{I}{\ell}\,\stirling{J}{m}\,U_{\ell,m}(s),
\end{equation}
where $U_{\ell,m}(s)=U_{m,\ell}(s)$, and $U_{\ell,m}(s)=0$ whenever $\ell>s$ or $m>s$. In particular, for every fixed $s\ge1$, $W_{I,J}(s)$ is a finite exponential polynomial in $I$ and~$J$ with bases at most~$s$, and for all $I,J\ge2$,
\[
W_{I,J}(1)=1,\qquad W_{I,J}(2)=-\stirling{I}{2}\,\stirling{J}{2}=-(2^{I-1}-1)(2^{J-1}-1).
\]
\end{proposition}

\begin{proof}
Grouping the columns of $A\in T_{I,J}$ into $m$ classes of equal columns and then the rows into $\ell$ classes of equal rows preserves $\beta(M_A)$ by the parallel-element rule (proof of Corollary~\ref{cor:BM}) and duality $\beta(M_A)=\beta(M_{A^\top})$ (Section~\ref{sec:consequences}), giving
\[
W_{I,J}(s)=\sum_{\ell=1}^{I}\sum_{m=1}^{J}\stirling{I}{\ell}\,\stirling{J}{m}\,U_{\ell,m}(s),
\]
with $U_{\ell,m}(s)=U_{m,\ell}(s)$.

We show by induction on $m\ge2$ that $\beta(M_A)\ge m$ for every $A\in T_{I,m}^\circ$ ($I\ge2$). For $m=2$, $A=[u\mid v]$ with $u=\one$ and $v\neq\one$; by duality, $\beta(M_A)=\beta(M_{A^\top})$ is the number of distinct entries of~$v$ (proof of Corollary~\ref{cor:BM}), which is at least~$2$. For $m\ge3$, let $c_m$ be the last column of~$A$ and let $A'\in T_{I,m-1}^\circ$ be obtained by deleting~$c_m$. Since $c_m$ has full support and $e_1,\dots,e_I$ span $\C^I$, $c_m$ is neither a loop nor a coloop of $M_A$, so $\beta(M_A)=\beta(M_{A'})+\beta(M_A/c_m)$. In $M_A/c_m$, the vectors $\bar e_1,\dots,\bar e_I$ form a circuit (as $c_m=\sum_{i=1}^I a_{im}e_i$ with every $a_{im}\neq0$) and span $\C^I/\langle c_m\rangle$. Every remaining column $c_j$ ($j<m$) is distinct from $c_m$ with first entry~$1$, so $\bar c_j\neq0$ and $\bar c_j$ lies in a circuit of $M_A/c_m$ with a nonempty subset of $\{\bar e_1,\dots,\bar e_I\}$. Thus $M_A/c_m$ is connected on $I+m-1\ge4$ elements, so $\beta(M_A/c_m)\ge1$~\cite{Crapo} and $\beta(M_A)\ge(m-1)+1=m$.

By duality, $\beta(M_A)\ge\max(\ell,m)$ on $T_{\ell,m}^{\circ\circ}$ for $\ell,m\ge2$. Hence $U_{\ell,m}(s)=0$ whenever $\max(\ell,m)>s$, which truncates the sum to~\eqref{eq:double_stirling}. Since $\stirling{I}{1}=1$, this gives $W_{I,J}(1)=U_{1,1}(1)=1$. For $s=2$, $U_{2,2}(2)=\chi(\C\setminus\{0,1\})=-1$ and $U_{1,m}(2)=U_{\ell,1}(2)=0$, giving $W_{I,J}(2)=-\stirling{I}{2}\,\stirling{J}{2}$.
\end{proof}

For $I=2$ the proof of Corollary~\ref{cor:BM} gives $U_{2,m}(s)=0$ for $s\neq m$ and $U_{2,m}(m)=(-1)^{m-1}(m-1)!$, the Euler characteristic of the space of $m-1$ distinct points of $\Cs\setminus\{1\}$, so that $W_{2,J}(s)=(-1)^{s-1}(s-1)!\,\stirling{J}{s}$.

In addition, $\sum_s U_{\ell,m}(s)=(-1)^{\ell+m-1}(\ell-1)!(m-1)!$ for all $\ell,m\ge2$. To see this, note that the Euler characteristic of $T_{I,m}^\circ$, the space of $m-1$ distinct points in $(\Cs)^{I-1}\setminus\{\one\}$, is $(-1)^{m-1}(m-1)!$, and grouping its rows as in the proof gives $(-1)^{m-1}(m-1)!=\sum_{\ell}\stirling{I}{\ell}\sum_sU_{\ell,m}(s)$ for every $I\ge2$. These equations determine the sums recursively in $I$, and the stated values satisfy them because $\sum_\ell(-1)^{\ell-1}(\ell-1)!\,\stirling{I}{\ell}=0$ for $I\ge2$, which is the coefficient of $t^I/I!$ in $\log(1+(e^t-1))=t$.

\section{Three-level variables}\label{sec:examples}

For $I=3$, the matroid $M_A$ is that of $J+3$ points in $\PP^2$: the coordinate points and the columns of $A$. When the columns are distinct and no three of the $J+3$ points are collinear, $M_A$ is uniform of rank three and $\beta(M_A)=\binom{J+1}2$; by Proposition~\ref{prop:leading} this is the largest value that occurs.

Table~\ref{tab:weights} lists the weights $W_{3,J}(s)$ for $J\le5$, Tables~\ref{tab:weights36} and~\ref{tab:weights37} those for $J=6,7$, and Table~\ref{tab:weights38} those of Computation~\ref{comp:W38} for $J=8$. For $J=2$ they are given by Corollary~\ref{cor:BM}; for $J=3$ and $J=4$ they are determined in Sections~\ref{sec:33} and~\ref{sec:34}; for $J=5,6,7$ they are assembled from Euler characteristics of matroid strata, computed by the recursion of Section~\ref{sec:strata}; and for $J=8$ they are computed in Section~\ref{sec:38}. With Theorem~\ref{thm:main} they give, for all $K\ge2$,
\begin{align}
\mldeg(\mathcal M_{3,3,K})&=26\cdot6^K-60\cdot5^K+36\cdot4^K+6\cdot3^K-9\cdot2^K+1,\label{eq:33}\\
\begin{split}\label{eq:34}
\mldeg(\mathcal M_{3,4,K})&=1272\cdot10^K-4224\cdot9^K+4878\cdot8^K-2088\cdot7^K+252\cdot6^K\\
&\qquad-288\cdot5^K+204\cdot4^K+14\cdot3^K-21\cdot2^K+1,
\end{split}\\
\begin{split}\label{eq:35}
\mldeg(\mathcal M_{3,5,K})&=188112\cdot15^K-849600\cdot14^K+1506240\cdot13^K-1286040\cdot12^K\\
&\qquad+487440\cdot11^K+480\cdot10^K-88440\cdot9^K+63180\cdot8^K-23040\cdot7^K\\
&\qquad+1610\cdot6^K-708\cdot5^K+780\cdot4^K+30\cdot3^K-45\cdot2^K+1,
\end{split}
\end{align}
whose first values are listed in Table~\ref{tab:values}, together with~\eqref{eq:36} and the formula of Proposition~\ref{prop:W37}. For $K=1$ every formula gives $1$, the maximum likelihood degree of the saturated model, and the table is symmetric, as Corollary~\ref{cor:sym} requires.

\begin{table}[htbp]
\centering
\caption{The weights $W_{3,J}(s)$, the Euler characteristics of the sets of $A$ with $\beta(M_A)=s$. For $J=2$ they are those of Corollary~\ref{cor:BM}, using $W_{3,2}=W_{2,3}$; for $J=3,4,5$ they are given by Propositions~\ref{prop:W33}, \ref{prop:W34}, and~\ref{prop:W35}.}\label{tab:weights}
\begin{tabular}{rrrrr}
\toprule
$s$ & $W_{3,2}(s)$ & $W_{3,3}(s)$ & $W_{3,4}(s)$ & $W_{3,5}(s)$\\
\midrule
$1$ & $1$ & $1$ & $1$ & $1$\\
$2$ & $-3$ & $-9$ & $-21$ & $-45$\\
$3$ & $2$ & $6$ & $14$ & $30$\\
$4$ &  & $36$ & $204$ & $780$\\
$5$ &  & $-60$ & $-288$ & $-708$\\
$6$ &  & $26$ & $252$ & $1610$\\
$7$ &  &  & $-2088$ & $-23040$\\
$8$ &  &  & $4878$ & $63180$\\
$9$ &  &  & $-4224$ & $-88440$\\
$10$ &  &  & $1272$ & $480$\\
$11$ &  &  &  & $487440$\\
$12$ &  &  &  & $-1286040$\\
$13$ &  &  &  & $1506240$\\
$14$ &  &  &  & $-849600$\\
$15$ &  &  &  & $188112$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\footnotesize
\caption{Maximum likelihood degrees of the $3\times J\times K$ models for $J=3,\dots,7$ (Propositions~\ref{prop:W33}--\ref{prop:W37}) and of the $4\times4\times K$ models (Proposition~\ref{prop:W44}). The rows for $3\times8\times K$ and $4\times5\times K$ are computational (Computations~\ref{comp:W38} and~\ref{comp:W45}); all of the $3\times8\times K$ entries shown and the $4\times5\times K$ entries for $K\le4$ are proved by symmetry.}\label{tab:values}
\begin{tabular}{crrrrrr}
\toprule
$K$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
$3\times3\times K$ & $31$ & $511$ & $5755$ & $52711$ & $426811$ & $3192631$\\
$3\times4\times K$ & $115$ & $5755$ & $172951$ & $3797491$ & $68382295$ & $1078502755$\\
$3\times5\times K$ & $391$ & $52711$ & $3797491$ & $183308911$ & $6785333491$ & $209126347711$\\
$3\times6\times K$ & $1267$ & $426811$ & $68382295$ & $6785333491$ & $486261533527$ & $27692462846371$\\
$3\times7\times K$ & $3991$ & $3192631$ & $1078502755$ & $209126347711$ & $27692462846371$ & $2790121140243151$\\
$3\times8\times K$ & $12355$ & $22628875$ & $15497224711$ & $5650363511491$ & $1332984432644935$ & $229552248604148275$\\
\midrule
$4\times4\times K$ & $675$ & $172951$ & $21353871$ & $1705024111$ & $101323813695$ & $4889010715471$\\
$4\times5\times K$ & $3451$ & $3797491$ & $1705024111$ & $431957838091$ & $74787346887151$ & $9854706567079291$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The \texorpdfstring{$3\times3$}{3x3} case}\label{sec:33}
We use two facts about $\beta$. If $M$ is a simple matroid of rank three on $n$ elements, then
\begin{equation}\label{eq:beta3}
\beta(M)=\binom{n-2}2-\sum_L\binom{|L|-1}2,
\end{equation}
the sum over the lines $L$ of $M$ with at least three elements. Indeed, $\beta(M)=(-1)^{\rk M-1}p_M'(1)$ for the characteristic polynomial $p_M(\lambda)=\sum_X\mu(\emptyset,X)\lambda^{\rk M-\rk X}$, the sum over the flats $X$ of $M$~\cite{Crapo}; here $p_M(\lambda)=\lambda^3-n\lambda^2+a\lambda-b$ with $a=\sum_L(|L|-1)$, the sum now over all rank-two flats, so $\beta(M)=3-2n+a$; and $\sum_L(|L|-1)=\binom n2-\sum_{|L|\ge3}\binom{|L|-1}2$. Second, if $e$ and $f$ are parallel elements of a matroid $M$ without loops, then $\beta(M)=\beta(M\setminus e)$, since $e$ is neither a loop nor a coloop (because $f$ spans it), and $M/e$ has the loop $f$.

\begin{proposition}\label{prop:W33}
The weights $W_{3,3}(1),\dots,W_{3,3}(6)$ are $1,-9,6,36,-60,26$, and $W_{3,3}(s)=0$ for $s>6$. Consequently,~\eqref{eq:33} holds for all $K\ge2$; in particular $\mldeg(\mathcal M_{3,3,3})=511$.
\end{proposition}

\begin{proof}
Write $A=[u\mid v\mid w]$ with $u=(1,1,1)^\top$ and $v=(1,v_2,v_3)^\top$, and regard $e_1,e_2,e_3,u,v,w$ as points of $\PP^2$; $M_A$ is their matroid. We apply~\eqref{eq:fubini} to each set $\{A:\beta(M_A)=s\}$ and the projection $A\mapsto v$; the fibers of the projection are copies of the torus $(\Cs)^2$ of points $w$. For each $v$ let $\varphi_v(s)$ be the Euler characteristic of the set of $w$ in the torus with $\beta(M_A)=s$. We show below that $\varphi_v$ depends only on which of three types $v$ belongs to; then $W_{3,3}(s)$ is the sum over the types of the Euler characteristic of the set of such $v$ times $\varphi_v(s)$. We record $\varphi_v$ via the exponential polynomial $\Phi_v(K)=\sum_s\varphi_v(s)s^K$.

Let $P_v=\{e_1,e_2,e_3,u,v\}$. Since $u$ and $v$ have no zero coordinate, three points of $P_v$ are collinear only if they are $e_i,u,v$ for some $i$, that is, if $v$ lies on one of the lines $v_2=v_3$, $v_3=1$, $v_2=1$ through $u$ and $e_1,e_2,e_3$, respectively, which meet only at $u$. This gives three types of $v$: the three sets $S_i$ of $v\neq u$ on the line through $e_i$ and $u$, each isomorphic to $\Cs\setminus\{1\}$, with $\chi(S_i)=-1$; the point $v=u$; and the complement $S_0$ of the three lines, with $\chi(S_0)=\chi((\Cs)^2)-3\chi(S_1)-1=2$.

For fixed $v$, let $\mathcal A_v$ be the arrangement of lines spanned by pairs of points of $P_v$. The matroid $M_A$ is determined by the set of lines of $\mathcal A_v$ that contain $w$, since $w$ equals a point $a$ of $P_v$ exactly when it lies on two lines through $a$. Two lines of $\mathcal A_v$ share at most one point of $P_v$; if three lines passed through a point outside $P_v$, the sets of points of $P_v$ on them would be pairwise disjoint, which requires six points. Hence the points lying on at least two lines of $\mathcal A_v$, which we call intersection points, are the points of $P_v$ and, outside $P_v$, the points where two lines containing disjoint sets of points of $P_v$ meet, each of which lies on exactly two lines. By additivity, the open part of a line $\ell$, the set of points on $\ell$ and on no other line, has Euler characteristic $2$ minus the number of intersection points on $\ell$, and the complement of $\mathcal A_v$ has Euler characteristic $3$ minus the sum of the Euler characteristics of the open parts minus the total number of intersection points. The point $w$ lies in the torus exactly when it avoids the three coordinate lines $e_ie_j$; in particular, since each intersection point outside $P_v$ lies on exactly two lines, it lies in the torus unless one of its two lines is a coordinate line. All the counts below are combinatorial, so $\varphi_v$ is constant on each type of $v$.

If $v\in S_0$, no three points of $P_v$ are collinear, $\mathcal A_v$ has $10$ lines, and there are $15$ intersection points outside $P_v$, so that each line contains five intersection points, two of them in $P_v$; nine of the $15$ lie on the coordinate lines, each of which meets the three lines spanned by the other three points. By~\eqref{eq:beta3} with the parallel-element rule, the strata of $w\in(\Cs)^2$ are:
\begin{itemize}
\item the complement of $\mathcal A_v$ ($\chi=3+30-20=13$, $\beta=6$);
\item the open parts of the seven noncoordinate lines ($\chi=-3$ each, $\beta=5$);
\item the six intersection points in the torus ($\chi=6$, $\beta=4$);
\item the two points $w\in\{u,v\}$ ($\chi=2$, $\beta=3$, for five points with no three collinear).
\end{itemize}
Thus $\Phi_v(K)=13\cdot6^K-21\cdot5^K+6\cdot4^K+2\cdot3^K$.

If $v\in S_i$, permuting the coordinates of $\PP^2$ we may take $i=1$. Then $\mathcal A_v$ consists of the line $m$ through $e_1,u,v$, the three coordinate lines, and the four lines $e_2u$, $e_2v$, $e_3u$, $e_3v$. The pairs of lines with disjoint sets of points of $P_v$ give seven intersection points outside $P_v$: $m\cap e_2e_3$, the four points where $e_1e_2$ meets $e_3u,e_3v$ and $e_1e_3$ meets $e_2u,e_2v$, and the two points $e_2u\cap e_3v$ and $e_2v\cap e_3u$, which lie in the torus. The line $e_2e_3$ contains three intersection points and every other line four. By~\eqref{eq:beta3} with the parallel-element rule, the strata of $w\in(\Cs)^2$ are:
\begin{itemize}
\item the complement of $\mathcal A_v$ ($\chi=3+15-12=6$, $\beta=5$);
\item the open parts of $e_2u,e_2v,e_3u,e_3v$ ($\chi=-2$ each, $\beta=4$);
\item the open part of $m$ ($\chi=-2$, $\beta=3$) and the two intersection points in the torus ($\chi=2$, $\beta=3$);
\item the two points $w\in\{u,v\}$ ($\chi=2$, $\beta=2$).
\end{itemize}
Thus $\Phi_v(K)=6\cdot5^K-8\cdot4^K+2\cdot2^K$, the terms in $3^K$ canceling.

If $v=u$, then $\beta(M_A)=\beta(M_{[u\mid w]})$ by the parallel-element rule, so $\Phi_u(K)$ is $\sum_sW_{3,2}(s)s^K=2\cdot3^K-3\cdot2^K+1$, by Corollary~\ref{cor:BM} and the symmetry $W_{3,2}=W_{2,3}$ noted after Corollary~\ref{cor:sym}.

Adding $2$ times the first of these, $-3$ times the second, and the third gives the stated weights, and Theorem~\ref{thm:main} with $(-1)^{(I-1)(J-1)}=1$ gives the formula.
\end{proof}

\subsection{The \texorpdfstring{$3\times4$}{3x4} case}\label{sec:34}
For $J=4$ we evaluate the weights by the method of Proposition~\ref{prop:W33}, adding one column at a time, with one more level of the line arrangements used there. Write the columns of $A\in T_{3,4}$ as $u=(1,1,1)^\top$, $v$, $w$, $x$, and regard them, together with $e_1,e_2,e_3$, as points of $\PP^2$; the torus of a column is the complement of the three coordinate lines $e_ie_j$. For a finite set $P$ of points let $\mathcal A(P)$ be the arrangement of the lines through two distinct points of $P$.

\begin{lemma}\label{lem:addpoint}
Let $P$ be a finite multiset of points of $\PP^2$ that spans $\PP^2$, and $x\notin P$. Then $\beta(P\cup\{x\})=\beta(P)+\ell_P(x)-2$, where $\ell_P(x)$ is the number of lines through $x$ that contain a point of $P$. If $x\in P$, then $\beta(P\cup\{x\})=\beta(P)$.
\end{lemma}

\begin{proof}
The second statement is the parallel-element rule of Section~\ref{sec:33}. If $x\notin P$, then $x$ is not a loop, and it is not a coloop because $P$ spans; so $\beta(P\cup\{x\})=\beta(P)+\beta(M/x)$. The contraction $M/x$ is the matroid of the images of the points of $P$ under projection from $x$: a loopless matroid of rank two whose parallel classes are the $\ell=\ell_P(x)$ lines through $x$ meeting $P$. Its simplification is $U_{2,\ell}$, and $\beta(U_{2,\ell})=\ell-2$.
\end{proof}

For $x$ outside $P$, $\ell_P(x)=|P|_{\mathrm{red}}-\sum_{L\ni x}(|L\cap P|_{\mathrm{red}}-1)$, the sum over the lines $L$ of $\mathcal A(P)$ through $x$, where $|\cdot|_{\mathrm{red}}$ is the number of distinct points. Hence the function
\[
\varphi_P(s)=\chi\bigl(\{x\ \text{in the torus}:\beta(P\cup\{x\})=s\}\bigr)
\]
is determined by the incidences of $\mathcal A(P)$ together with the coordinate lines, by the additivity computation of Proposition~\ref{prop:W33}: the open part of a line $L$ of $\mathcal A(P)$, not a coordinate line, in the torus has Euler characteristic $2$ minus the number of points of $L$ on the coordinate lines minus the number of points of $L$ in the torus lying on another line of $\mathcal A(P)$, and the complement of $\mathcal A(P)$ in the torus has Euler characteristic $0$ minus the Euler characteristics of these open parts and of these points.

Now fix $v$ and put $P_v=\{e_1,e_2,e_3,u,v\}$. Let $\mathcal A_2(v)$ be the arrangement consisting of $\mathcal A(P_v)$, the coordinate lines, and the lines through a point $a\in P_v$ and a point $q$ where two lines of $\mathcal A(P_v)$ meet.

\begin{lemma}\label{lem:level2}
For $w$ in the torus, the incidences of $\mathcal A(P_v\cup\{w\})$ together with the coordinate lines, and hence $\varphi_{P_v\cup\{w\}}$, depend only on the set of lines of $\mathcal A_2(v)$ that contain $w$.
\end{lemma}

\begin{proof}
The lines of $\mathcal A(P_v\cup\{w\})$ are the lines of $\mathcal A(P_v)$ and the lines $wa$ with $a\in P_v$, $a\ne w$. The line $wa$ contains a further point $b$ of $P_v$, or equals a line of $\mathcal A(P_v)$, exactly when $w$ lies on the line $ab$ of $\mathcal A(P_v)$. Consider a point $p\ne w$ on a new line $wa$ and on two other lines of the arrangement (a coordinate line counts as a line here). If one of these is another new line $wb\ne wa$, then $p\in wa\cap wb=\{w\}$, which is excluded. So both are lines $L,L'$ of $\mathcal A(P_v)$ or coordinate lines, $p=q$ is their intersection point, and $wa$ passes through $q$, that is, $w$ lies on the line $aq$ of $\mathcal A_2(v)$. All coincidences among the lines of $\mathcal A(P_v\cup\{w\})$ away from $w$, including whether an intersection point lies on a coordinate line, are therefore recorded by the lines of $\mathcal A_2(v)$ through $w$; at $w$ itself they are the lines $wa$ and the lines of $\mathcal A(P_v)$ through $w$.
\end{proof}

By Lemma~\ref{lem:level2} and~\eqref{eq:fubini}, the function
\[
F_v(s)=\chi\bigl(\{(w,x):\beta(M_{[u\mid v\mid w\mid x]})=s\}\bigr)
\]
is the sum, over the cells of $\mathcal A_2(v)$ in the torus (its complement, the open parts of its lines, and its intersection points), of the Euler characteristic of the cell times $\varphi_{P_v\cup\{w\}}$ for any $w$ in the cell. These Euler characteristics are again determined by the incidences of $\mathcal A_2(v)$.

It remains to integrate $F_v$ over $v=(1,y,z)^\top$. The lines of $\mathcal A_2(v)$ are spanned by $25$ vectors whose entries are polynomials in $y$ and $z$ (for generic $v$, the $10$ lines of $\mathcal A(P_v)$ and the $15$ lines joining a point of $P_v$ to the intersection point of two lines through disjoint pairs of the other four points). By the two lemmas, $F_v$ depends only on which of these vectors vanish, which pairs are proportional, and which triples are linearly dependent. A triple is dependent where its determinant vanishes, and the irreducible factors of these $\binom{25}3$ determinants, apart from $y$ and $z$, which do not vanish on the torus, are $53$ curves in $(\Cs)^2$: $18$ lines, $27$ conics, and $8$ cubics, all rational. Two of the vectors are proportional, or one vanishes, along one of these curves or at the point $v=u$, which also lies on $32$ of the curves. Hence $F_v$ is constant on the complement of the curves, on each curve minus its intersections with the others, and at each intersection point. There are $738$ intersection points in the torus, forming $344$ orbits under $\mathrm{Gal}(\overline{\mathbb Q}/\mathbb Q)$, of degree at most $4$; $70$ of them are rational points. Each curve has a parametrization by $\PP^1$, from a rational point for the lines and conics and from a rational double point for the cubics, which is bijective away from the singular points, and the singular points in the torus are intersection points. The Euler characteristic of each open part of a curve is therefore $2$ minus the number of parameter values that map to the coordinate lines, to the line at infinity, or to intersection points; it is $-6$, $-32$, or $-54$.

\begin{proposition}\label{prop:W34}
The weights $W_{3,4}(1),\dots,W_{3,4}(10)$ are
\[
1,\ -21,\ 14,\ 204,\ -288,\ 252,\ -2088,\ 4878,\ -4224,\ 1272,
\]
and $W_{3,4}(s)=0$ for $s>10$. Consequently,~\eqref{eq:34} holds for all $K\ge2$.
\end{proposition}

\begin{proof}
By the discussion above, $W_{3,4}(s)=\sum_\sigma\chi(\sigma)\,F_\sigma(s)$, the sum over the strata $\sigma$ of the torus of $v$ just described, with $F_\sigma$ the common value of $F_v$ on $\sigma$. We computed the strata, their Euler characteristics, and the values $F_\sigma$ in exact arithmetic. For the $668$ irrational intersection points, in $274$ orbits, $F_\sigma$ is computed at the reduction of the point modulo a prime at which it is defined, after checking that the vanishing, proportionality, and dependence pattern of the $25$ vectors there is the same as at the point itself, computed in the residue field of its orbit; since $F_v$ depends only on this pattern and Lemmas~\ref{lem:addpoint} and~\ref{lem:level2} hold over any field, the value is the same. Grouping the strata by the value of $F_\sigma$ gives the twelve level sets of Table~\ref{tab:types34}, and the weighted sum is the stated list. The formula follows from Theorem~\ref{thm:main}.
\end{proof}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{The level sets of $v\mapsto F_v$ on the torus, their Euler characteristics, and the values $F_v(s)$ for $s=1,\dots,10$. Here $d_1,d_2,d_3$ are the diagonal points of the quadrangle $e_1e_2e_3u$, and $\omega$ is a primitive cube root of unity. The second row consists of the lines $d_id_j$ and the conics through $e_1,e_2,e_3$ to which the group $S_3\times\mathbb Z/2$ described below maps them; for $\{i,j,k\}=\{1,2,3\}$, the six conics pass through $u$, $e_i$, $e_j$, are tangent at $e_i$ to $e_ie_k$, and are tangent at $u$ to $ue_k$, and the three conics pass through $u$ and are tangent at $e_i$ and $e_j$ to $e_ie_k$ and $e_je_k$.}\label{tab:types34}
\begin{tabular}{lrrrrrrrrrrr}
\toprule
level set of $v$ & $\chi$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$\\
\midrule
generic & $120$ & & & $4$ & $30$ & $-93$ & $47$ & $-456$ & $1572$ & $-1710$ & $606$\\
lines $d_id_j$, images & $-60$ & & & $4$ & $30$ & $-93$ & $47$ & $-454$ & $1566$ & $-1704$ & $604$\\
six conics & $-60$ & & & $4$ & $30$ & $-93$ & $45$ & $-448$ & $1560$ & $-1702$ & $604$\\
three conics & $-30$ & & & $4$ & $30$ & $-91$ & $37$ & $-436$ & $1552$ & $-1700$ & $604$\\
$12$ pts, $\mathbb Q(\sqrt{-3})$ & $12$ & & & $4$ & $30$ & $-93$ & $43$ & $-438$ & $1542$ & $-1688$ & $600$\\
$12$ pts, $\mathbb Q(\sqrt5)$ & $12$ & & & $4$ & $30$ & $-91$ & $33$ & $-416$ & $1516$ & $-1672$ & $596$\\
$6$ pts, $\mathbb Q(\sqrt{-3})$ & $6$ & & & $4$ & $30$ & $-91$ & $37$ & $-432$ & $1540$ & $-1688$ & $600$\\
$(1,\omega^2,\omega)$, $(1,\omega,\omega^2)$ & $2$ & & & $4$ & $30$ & $-87$ & $17$ & $-396$ & $1512$ & $-1680$ & $600$\\
lines $ue_i$ & $-12$ & & $4$ & & $-34$ & & $8$ & $280$ & $-444$ & $186$ & \\
$6$ harmonic pts on $ue_i$ & $6$ & & $4$ & & $-34$ & & $10$ & $274$ & $-438$ & $184$ & \\
$(1,\pm1,\pm1)\ne u$ & $3$ & & $4$ & & $-32$ & $-10$ & $28$ & $260$ & $-434$ & $184$ & \\
$u$ & $1$ & $1$ & $-9$ & $6$ & $36$ & $-60$ & $26$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

The rows of Table~\ref{tab:types34} are unions of orbits of a group of order $12$ acting on the torus of $v$. Scaling the rows of $A$ by the inverses of the entries of $v$ and exchanging the columns $u$ and $v$ shows that $\beta(M_{[u\mid v\mid w\mid x]})=\beta(M_{[u\mid v^{-1}\mid w/v\mid x/v]})$, with entrywise inverses and quotients; since $(w,x)\mapsto(w/v,x/v)$ is an automorphism of the torus, $F_{v^{-1}}=F_v$. With the permutations of the rows of $A$ this gives the group $S_3\times\mathbb Z/2$, under which $F_v$ is invariant. The inversion exchanges the lines $d_id_j$ with conics through $e_1,e_2,e_3$; it does not preserve $\beta(M_A)$ itself. On the line $ue_i$, let $q_i$ be its intersection with $e_je_k$. The three points $(1,\pm1,\pm1)^\top$ other than $u$ are the harmonic conjugates of $u$ with respect to $e_i$ and $q_i$, and the six harmonic points are the harmonic conjugates of $q_i$ with respect to $u$ and $e_i$ and of $e_i$ with respect to $u$ and $q_i$.

Point counts over finite fields give the same weights independently (Appendix~\ref{app:counts}).

\subsection{Matroid strata}\label{sec:strata}
For $J\ge5$ we assemble the weights from Euler characteristics of realization spaces of matroids. Write $T_{3,m}^{\circ}\subseteq T_{3,m}$ for the matrices with pairwise distinct columns, and let $V_m(s)$ be the Euler characteristic of $\{A\in T_{3,m}^{\circ}:\beta(M_A)=s\}$. Grouping the columns of $A\in T_{3,J}$ into classes of equal columns, and using the fact that $\beta$ is unchanged by deleting a parallel element (Section~\ref{sec:33}), gives
\begin{equation}\label{eq:stirling}
W_{3,J}(s)=\sum_{m=1}^{J}\stirling{J}{m}\,V_m(s),
\end{equation}
where $\stirling{J}{m}$ counts the partitions of $[J]$ into $m$ classes. The sum $\sum_sV_m(s)=(-1)^{m-1}(m-1)!$ is the Euler characteristic of the space of $m-1$ distinct points in $(\Cs)^2\setminus\{(1,1)\}$.

A simple matroid $M$ of rank three on a finite set $E$ is determined by its \emph{lines}, the rank-two flats with at least three elements; the lines and the pairs not contained in a line are the rank-two flats, which we simply call the \emph{flats} of $M$. A \emph{frame} of $M$ is a set $F$ of four elements no three of which lie on a line. For a frame $F$, the realization space $X(M)$ is the set of injective maps $E\to\PP^2$ with matroid exactly $M$ that send the elements of $F$ to $e_1,e_2,e_3,(1,1,1)^\top$; since the configurations with matroid $M$ have trivial stabilizer in $\mathrm{PGL}_3$, it is isomorphic to the space of such configurations modulo $\mathrm{PGL}_3$, so it does not depend on $F$ or on the labeling of $E$. These are the strata of the moduli space of points in $\PP^2$ studied by Agostini, Brysiewicz, Fevola, K\"uhne, Sturmfels, and Telen~\cite{ABFKST}.

For $A\in T_{3,m}^{\circ}$, the points $e_1,e_2,e_3$ and the columns of $A$ are $m+3$ distinct points of $\PP^2$, of which $e_1,e_2,e_3$ and the first column $(1,1,1)^\top$ form a frame, and no column lies on a line $e_ie_j$. Hence $T_{3,m}^{\circ}$ is the disjoint union, over the simple matroids $M$ of rank three on these labeled points satisfying these two conditions, of the realization spaces $X(M)$. Grouping the labeled matroids by isomorphism type,
\begin{equation}\label{eq:strata}
V_m(s)=\sum_{\beta(M)=s}\lambda(M)\,\chi(X(M)),
\end{equation}
the sum over isomorphism types of simple rank-three matroids on $m+3$ elements, where $\lambda(M)$ is the number of admissible labelings divided by the order of the automorphism group of $M$. We list these matroids by adding the elements outside the frame one at a time: deleting an element outside a frame $F$ leaves a simple rank-three matroid with the frame $F$, and the simple single-element extensions of a simple rank-three matroid are obtained by adding the new element to each flat in a set of pairwise disjoint flats, as described below.

To compute $\chi(X(M))$ we refine the deletion fibration of~\cite[Lemma~2.3]{ABFKST}. Let $F$ be a frame of $M$ and $a\in E\setminus F$, and let $N=M\setminus a$. Let $S_a$ be the set of flats $L\setminus\{a\}$ of $N$, for the lines $L$ of $M$ through $a$; its elements are pairwise disjoint. Conversely, for a set $S$ of pairwise disjoint flats of $N$, let $N+S$ be the matroid on $E$ obtained by adding $a$ to each flat in $S$, so that $M=N+S_a$.

\begin{lemma}\label{lem:refined}
Let $N$ be a simple rank-three matroid with a frame and $S$ a set of at most two pairwise disjoint flats of $N$. Then
\[
\sum_{S'\supseteq S}\chi\bigl(X(N+S')\bigr)=c_S\,\chi\bigl(X(N)\bigr),\qquad
c_S=\begin{cases}3-|N|,&S=\emptyset,\\2-|L|,&S=\{L\},\\1,&|S|=2,\end{cases}
\]
the sum over the sets $S'$ of pairwise disjoint flats of $N$ containing $S$.
\end{lemma}

\begin{proof}
Let $Y$ be the set of pairs $(P,x)$ with $P\in X(N)$ and $x\in\PP^2$ not a point of $P$ and lying on the line spanned by $P(L)$ for every $L\in S$. The flats of $N$ whose span contains $x$ are pairwise disjoint, since two flats meeting in a point and both spanning lines through $x$ would span the same line; they form a set $S'\supseteq S$, and $(P,x)\mapsto P\cup\{a\mapsto x\}$ identifies the part of $Y$ with a given $S'$ with $X(N+S')$. The fiber of $Y\to X(N)$ over $P$ is $\PP^2$ minus $|N|$ points if $S=\emptyset$; the line spanned by $P(L)$ minus the $|L|$ points of $P$ on it if $S=\{L\}$; and the intersection point of two lines if $S=\{L,L'\}$, which is not a point of $P$ since $L\cap L'=\emptyset$. Its Euler characteristic is $c_S$ for every $P$, and~\eqref{eq:fubini} gives the identity.
\end{proof}

\begin{proposition}\label{prop:recursion}
If $a\in E\setminus F$ lies on at most two lines of $M$, then
\[
\chi(X(M))=c_{S_a}\,\chi(X(M\setminus a))-\sum_{S'\supsetneq S_a}\chi\bigl(X((M\setminus a)+S')\bigr),
\]
and every matroid $(M\setminus a)+S'$ with $S'\supsetneq S_a$ has $\beta<\beta(M)$.
\end{proposition}

\begin{proof}
The identity is Lemma~\ref{lem:refined} with $N=M\setminus a$ and $S=S_a$. Adding $a$ to a flat with $k\ge2$ elements increases $\sum_L\binom{|L|-1}2$ by $k-1\ge1$, so by~\eqref{eq:beta3} each flat of $S'\setminus S_a$ lowers $\beta$.
\end{proof}

Applying Proposition~\ref{prop:recursion} recursively, with induction on the number of elements and on $\beta$, expresses $\chi(X(M))$ for every simple rank-three matroid with a frame in terms of the matroids on four elements, for which $\chi(X(M))=1$, and the \emph{base cases}: the matroids in which, for every frame, every element outside it lies on at least three lines. We handle the matroids up to isomorphism, which we test exactly. On at most nine elements there are twelve base cases (Table~\ref{tab:base}), and on ten elements there are $151$, listed with their Euler characteristics in the companion repository.

For each base case we fix a frame and order the other elements so that each lies on a line of $M$ through two earlier ones. An element on two such lines is their intersection point, and an element on one line through $p,q$ is $p+tq$ with a new parameter $t$; this parametrizes each realization exactly once. The remaining lines of $M$ give polynomial equations in the parameters, and the other triples give inequations. If an inequation vanishes identically or the equations are inconsistent, $X(M)=\emptyset$. All the base cases on at most nine elements, and $140$ of those on ten, need at most two parameters and lead to at most one equation. For these we project to the first parameter. Regard the equation (if any), and the product of the equation and all the inequations, as polynomials in the second parameter with coefficients in the first; off the roots of their leading coefficients and contents and of the discriminant of the squarefree part of the product, the fibers are finite sets, or the line minus a finite set, of constant cardinality, and the fiber over a root of an irreducible factor $h$ is computed over $\mathbb Q[t]/(h)$, the same for all conjugate roots. For the remaining eleven, ten with three parameters and one with two parameters and several equations, we project along one parameter and run Euclid's algorithm on the equations and inequations as polynomials in it, branching on whether each leading coefficient vanishes; this partitions the space of the other parameters into constructible cells, given by equations and inequations, over each of which the fibers have constant Euler characteristic (either a constant number of points, or $\C$ minus a constant number of points), and we recurse on the cells. All arithmetic is exact, over $\mathbb Q$ and over number fields.

\begin{table}[htbp]
\centering\footnotesize
\caption{The base cases on at most nine elements and their Euler characteristics, with elements labeled $1,\dots,9$.}\label{tab:base}
\begin{tabular}{lrl}
\toprule
lines & $\chi(X(M))$ & remark\\
\midrule
$123,147,156,245,267,346,357$ & $0$ & Fano plane\\
$125,136,147,238,267,345,468,578$ & $2$ & M\"obius--Kantor; over $\mathbb Q(\sqrt{-3})$\\
$127,136,1589,238,249,256,345,379,4678$ & $0$ & not realizable over $\C$\\
$129,147,168,235,248,349,367,456,5789$ & $2$ & over $\mathbb Q(\sqrt{5})$\\
$129,138,147,234,268,359,367,456,489,578$ & $2$ & over $\mathbb Q(i)$\\
$123,168,179,245,289,346,359,478,567$ & $-3$ & a $(9_3)$\\
$123,159,168,245,289,346,379,478,567$ & $-2$ & a $(9_3)$\\
$123,159,168,245,289,346,358,379,478,567$ & $0$ & not realizable over $\C$\\
$126,139,147,158,237,248,259,345,368,469,567$ & $0$ & Hesse minus a line\\
$126,139,147,158,237,248,259,345,368,469,567,789$ & $2$ & Hesse; over $\mathbb Q(\sqrt{-3})$\\
$126,137,148,159,238,249,345,467,568,789$ & $-3$ & \\
$127,138,156,239,245,346,478,589,679$ & $8$ & Pappus\\
\bottomrule
\end{tabular}
\end{table}

As checks of this procedure, the direct computation from a parametrization agrees with the recursion for $150$ further strata with at most two parameters, and each of the eleven Euler characteristics computed by the general method agrees with a second computation from a different frame and parametrization. Further checks are described in Sections~\ref{sec:35}--\ref{sec:37}.

\subsection{The \texorpdfstring{$3\times5$}{3x5} and \texorpdfstring{$3\times6$}{3x6} cases}\label{sec:35}

\begin{proposition}\label{prop:W35}
The weights $W_{3,5}(1),\dots,W_{3,5}(15)$ are
\[
\begin{gathered}
1,\ -45,\ 30,\ 780,\ -708,\ 1610,\ -23040,\ 63180,\\
-88440,\ 480,\ 487440,\ -1286040,\ 1506240,\ -849600,\ 188112,
\end{gathered}
\]
and $W_{3,5}(s)=0$ for $s>15$. Consequently,~\eqref{eq:35} holds for all $K\ge2$.
\end{proposition}

\begin{proposition}\label{prop:W36}
The weights $W_{3,6}(s)$ are those of Table~\ref{tab:weights36}; they are nonzero exactly for $1\le s\le21$. Consequently, for all $K\ge2$,
\begin{equation}\label{eq:36}
\begin{aligned}
\mldeg(\mathcal M_{3,6,K})&=74570400\cdot21^K-438750000\cdot20^K+1082211840\cdot19^K\\
&\quad-1432087920\cdot18^K+1062738000\cdot17^K-392337360\cdot16^K\\
&\quad+15302880\cdot15^K+31727520\cdot14^K+7858080\cdot13^K-17962320\cdot12^K\\
&\quad+7459920\cdot11^K-149520\cdot10^K-957480\cdot9^K+533070\cdot8^K\\
&\quad-168120\cdot7^K+8220\cdot6^K+360\cdot5^K+2460\cdot4^K+62\cdot3^K-93\cdot2^K\\
&\quad+1.
\end{aligned}
\end{equation}
In particular $\mldeg(X(3,9))=74570400$, and for nine points with one three-point line, two three-point lines meeting in a point, and two disjoint three-point lines, $\chi(X(M))$ is $-6750000$, $730656$, and $565704$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:W35} and~\ref{prop:W36}]
By~\eqref{eq:stirling} and~\eqref{eq:strata}, the weights $W_{3,J}$ for $J\le6$ are determined by the Euler characteristics $\chi(X(M))$ of the simple rank-three matroids on at most nine elements with a frame. The recursion of Proposition~\ref{prop:recursion}, with the base cases of Table~\ref{tab:base} computed as above, gives all of them, and summing as in~\eqref{eq:strata} and~\eqref{eq:stirling} gives the stated weights; the remaining assertions follow from Theorem~\ref{thm:main} and Proposition~\ref{prop:leading}. The same computation gives the weights $W_{3,3}$ and $W_{3,4}$ of Propositions~\ref{prop:W33} and~\ref{prop:W34}, which were proved differently.
\end{proof}

\begin{table}[htbp]
\centering
\caption{The weights $V_6(s)$ of six distinct columns and $W_{3,6}(s)$, related by~\eqref{eq:stirling}.}\label{tab:weights36}
\begin{tabular}{rrr}
\toprule
$s$ & $V_6(s)$ & $W_{3,6}(s)$\\
\midrule
$1$ & & $1$\\
$2$ & & $-93$\\
$3$ & & $62$\\
$4$ & & $2460$\\
$5$ & & $360$\\
$6$ & $-360$ & $8220$\\
$7$ & & $-168120$\\
$8$ & & $533070$\\
$9$ & $10080$ & $-957480$\\
$10$ & $-48600$ & $-149520$\\
$11$ & $148320$ & $7459920$\\
$12$ & $1328280$ & $-17962320$\\
$13$ & $-14735520$ & $7858080$\\
$14$ & $44471520$ & $31727520$\\
$15$ & $12481200$ & $15302880$\\
$16$ & $-392337360$ & $-392337360$\\
$17$ & $1062738000$ & $1062738000$\\
$18$ & $-1432087920$ & $-1432087920$\\
$19$ & $1082211840$ & $1082211840$\\
$20$ & $-438750000$ & $-438750000$\\
$21$ & $74570400$ & $74570400$\\
\bottomrule
\end{tabular}
\end{table}

\emph{Checks.} The weights of Proposition~\ref{prop:W35} are also obtained, independently and without proof, from point counts over finite fields (Appendix~\ref{app:counts}). They pass checks from the symmetry of the model: for $K=2$ they agree with the $2\times3\times5$ value of Corollary~\ref{cor:BM}, and the $3\times5\times3$ and $3\times5\times4$ models give the values $52711$ and $3797491$ of the $3\times3\times5$ and $3\times4\times5$ models. The coefficient $188112$ of $15^K$ is $\mldeg(X(3,8))$~\cite{CEGM}, as Proposition~\ref{prop:leading} requires. For $J=6$, formula~\eqref{eq:36} gives $1$, $1267$, $426811$, $68382295$, and $6785333491$ for $K=1,\dots,5$, the maximum likelihood degrees of the saturated model and of the $2\times3\times6$, $3\times3\times6$, $3\times4\times6$, and $3\times5\times6$ models, and $\sum_sV_6(s)=-120=-5!$. Independently of the strata, $V_6(s)=0$ for $s<6$ and $V_6(6)=-360$, by the following argument for $A\in T_{3,m}^{\circ}$, $m\ge5$. Starting from the frame formed by $e_1,e_2,e_3$ and one column, which has $\beta=1$, add the other columns one at a time. By Lemma~\ref{lem:addpoint} each step adds $\ell-2\ge1$ to $\beta$, where $\ell$ is the number of lines through the added column $x$ that contain earlier points, since the lines $xe_1,xe_2,xe_3$ are distinct. Hence $\beta(M_A)\ge m$, and if equality holds then, for every order, every earlier point lies on one of the lines $xe_i$; in particular any two columns are collinear with some $e_i$. If a line through some $e_i$ contained $k\ge3$ columns but not all of them, a column $y$ off it would be collinear with each of these and some $e_j$, $j\ne i$, which is impossible since the two lines $ye_j$ meet it in at most two points; and if every such line contains at most two columns, each column is collinear with at most three others, so $m\le4$. Conversely, if all the columns lie on the line through $(1,1,1)^\top$ and $e_i$, it is the only line with at least three points, and it has $m+1$ points, so $\beta(M_A)=\binom{m+1}2-\binom m2=m$ by~\eqref{eq:beta3}. So for $m\ge5$, $\beta(M_A)=m$ exactly when all the columns lie on one of these three lines, which gives $V_6(s)=0$ for $s<6$ and $V_6(6)=3\cdot(-1)(-2)(-3)(-4)(-5)=-360$, as in Table~\ref{tab:weights36}.

\emph{Comparison with~\cite{ABFKST}.} Agostini, Brysiewicz, Fevola, K\"uhne, Sturmfels, and Telen developed a framework for computing the maximum likelihood degrees of these strata, from a parametrization of each stratum and the likelihood equations on it, solved numerically and certified, and carried it out for all matroids on at most nine elements~\cite[Thm.*~4.2]{ABFKST}, \cite{ABFKSTdata}. Since the realization spaces of rank-three matroids on at most eleven elements realizable over $\C$ are smooth~\cite{CoreyLuber}, $\chi(X(M))=(-1)^{\dim X(M)}\mldeg(X(M))$ by Huh's theorem~\cite{Huh}, so their values can be compared with ours. For all $451$ strata with a frame on seven to nine elements in~\cite{ABFKSTdata}, $|\chi(X(M))|$ equals the listed maximum likelihood degree whenever that is nonzero. The database lists degree $0$ for nine strata on nine elements, matroids 12, 19, 23, 78, 81, 106, 117, 119, and 226, for which $\chi(X(M))$ is $96$, $-938$, $-1312$, $-3$, $-2$, $-5$, $-40$, $-39$, and $18$; for matroids 81, 106, 117, 119, and 226, the likelihood equations in the formulation of~\cite{ABFKST}, solved exactly modulo a large prime with msolve~\cite{msolve}, have $2$, $5$, $40$, $39$, and $18$ solutions, in agreement with these values. For the four strata of Proposition~\ref{prop:W36}, whose maximum likelihood degrees are underlined in~\cite[Thm.*~4.2]{ABFKST}, that is, numerical values without certification~\cite[Rem.~4.3]{ABFKST}, the first three agree up to sign, and for the last their table lists $565706$.

\subsection{The \texorpdfstring{$3\times7$}{3x7} case}\label{sec:37}

\begin{proposition}\label{prop:W37}
The weights $W_{3,7}(s)$ are those of Table~\ref{tab:weights37}; they are nonzero exactly for $1\le s\le28$. Consequently, for all $K\ge2$,
\[
\mldeg(\mathcal M_{3,7,K})=\sum_{s=1}^{28}W_{3,7}(s)\,s^K;
\]
in particular $\mldeg(\mathcal M_{3,7,7})=2790121140243151$ and $\mldeg(\mathcal M_{3,7,8})=229552248604148275$. The maximum likelihood degree of $X(3,10)$ is $73015788960$.
\end{proposition}

\begin{proof}
As for Propositions~\ref{prop:W35} and~\ref{prop:W36}, now with the matroids on ten elements: the recursion of Proposition~\ref{prop:recursion} needs, besides the base cases of Table~\ref{tab:base}, the $151$ base cases on ten elements, whose Euler characteristics we computed as described in Section~\ref{sec:strata}. Summing as in~\eqref{eq:strata} gives $V_7$, and~\eqref{eq:stirling} gives $W_{3,7}$. The last assertion is Proposition~\ref{prop:leading}.
\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{The weights $V_7(s)$ of seven distinct columns and $W_{3,7}(s)$, related by~\eqref{eq:stirling}.}\label{tab:weights37}
\begin{tabular}{rrr}
\toprule
$s$ & $V_7(s)$ & $W_{3,7}(s)$\\
\midrule
$1$ & & $1$\\
$2$ & & $-189$\\
$3$ & & $126$\\
$4$ & & $6636$\\
$5$ & & $17220$\\
$6$ & & $33866$\\
$7$ & $2160$ & $-1031040$\\
$8$ & & $3723300$\\
$9$ & & $-7734720$\\
$10$ & & $-2289000$\\
$11$ & $-75600$ & $71280720$\\
$12$ & $231840$ & $-151919880$\\
$13$ & $-1471680$ & $-100044000$\\
$14$ & $8104320$ & $823062240$\\
$15$ & $-27165600$ & $261275280$\\
$16$ & $240201360$ & $-7998883200$\\
$17$ & $-858453120$ & $21459044880$\\
$18$ & $-5342001840$ & $-35415848160$\\
$19$ & $47215289520$ & $69941738160$\\
$20$ & $-112893873120$ & $-122107623120$\\
$21$ & $-62948622240$ & $-61382643840$\\
$22$ & $968958753840$ & $968958753840$\\
$23$ & $-2544307279920$ & $-2544307279920$\\
$24$ & $3643099246080$ & $3643099246080$\\
$25$ & $-3214074155040$ & $-3214074155040$\\
$26$ & $1748787516000$ & $1748787516000$\\
$27$ & $-540872035200$ & $-540872035200$\\
$28$ & $73015788960$ & $73015788960$\\
\bottomrule
\end{tabular}
\end{table}

The weights pass the checks of Section~\ref{sec:35}: $V_7(7)=3\cdot6!=2160$ by the argument given there for $V_6(6)$, $V_7(s)=0$ for $s<7$, $\sum_sV_7(s)=6!$, and for $K=2,\dots,6$ the formula of Proposition~\ref{prop:W37} gives the values of the $3\times K\times7$ models from Corollary~\ref{cor:BM},~\eqref{eq:33}--\eqref{eq:35}, and~\eqref{eq:36}, listed in Table~\ref{tab:values}. These checks test the recursion and the assembly of the weights, but not the Euler characteristics of the base cases on ten elements: in the cases we tried, changing one of these values leaves all of the checks satisfied and changes only the coefficients of the larger bases. They are checked independently by point counts in Appendix~\ref{app:counts}.

\subsection{The \texorpdfstring{$3\times8$}{3x8} case}\label{sec:38}
In addition to the base cases on at most ten elements, the recursion of Proposition~\ref{prop:recursion} for $J=8$ needs $16234$ base cases on eleven elements. We computed the Euler characteristics of all but $946$ of them in exact arithmetic, as in Section~\ref{sec:strata}. For the remaining $946$ we used Huh's theorem~\cite{Huh} in reverse. The realization spaces of rank-three matroids on at most eleven elements are smooth~\cite{CoreyLuber}, and the parametrization of Section~\ref{sec:strata} embeds $X(M)$ as a closed subvariety of a torus whose coordinates are the irreducible factors of the nonvanishing $3\times3$ minors giving the inequations of Section~\ref{sec:strata} (including the parameters, which are nonzero by simplicity of $M$). Hence $(-1)^{\dim X(M)}\chi(X(M))$ is the number of critical points on $X(M)$ of a product of powers of these factors with generic exponents. Introducing reciprocal variables to invert the nonvanishing factors, a Lagrange multiplier for each defining equation of $X(M)$, and random integer exponents, we computed the degree of the resulting zero-dimensional critical ideal (the number of solutions over $\overline{\mathbb F}_p$) with msolve~\cite{msolve} modulo a prime near $2^{30}$. When the single defining equation $f=aw+b$ was linear in a parameter $w$ with $\gcd(a,b)=1$, we sometimes split $X(M)$ into the open piece $\{a\neq0\}$ (eliminating $w=-b/a$) and the locus $\{a=b=0\}$, counting critical points on the former (which is smooth, and verified to be very affine) and evaluating $\chi$ on the latter in exact arithmetic; by additivity, $\chi(X(M))$ is their sum. For all but a few of these base cases, repeating the count with different exponents and modulo a second prime gave the same result.

\begin{computation}\label{comp:W38}
The weights $W_{3,8}(s)$ are those of Table~\ref{tab:weights38}; they are nonzero exactly for $1\le s\le36$. Consequently, for all $K\ge2$,
\[
\mldeg(\mathcal M_{3,8,K})=\sum_{s=1}^{36}W_{3,8}(s)\,s^K;
\]
in particular $\mldeg(\mathcal M_{3,8,8})=31235348823066292471$. The maximum likelihood degree of $X(3,11)$ is $164920767258240$.
\end{computation}

Two points are not proved: that the chosen exponents are generic, and that each count modulo a prime equals the number of critical points over $\C$ (which holds for all but finitely many primes). Given these, the weights follow as in the proof of Proposition~\ref{prop:W37}: summing as in~\eqref{eq:strata} gives $V_8$, and~\eqref{eq:stirling} gives $W_{3,8}$; the last assertion is Proposition~\ref{prop:leading}.

The critical-point counts agree with the exact Euler characteristics on those base cases for which both were computed. The weights pass the checks of Section~\ref{sec:35}: $V_8(8)=-3\cdot7!=-15120$ by the argument given there for $V_6(6)$, $V_8(s)=0$ for $s<8$, $\sum_sV_8(s)=-7!$, and for $K=1,\dots,7$ the formula of Computation~\ref{comp:W38} gives $1$ (for $K=1$) and the values of the $3\times K\times8$ models listed in Table~\ref{tab:values}. As with Proposition~\ref{prop:W37}, these checks do not test the Euler characteristics of the base cases on eleven elements.

\begin{table}[htbp]
\centering
\small
\caption{The weights $V_8(s)$ of eight distinct columns and $W_{3,8}(s)$ of Computation~\ref{comp:W38}, related by~\eqref{eq:stirling}.}\label{tab:weights38}
\begin{tabular}{rrr}
\toprule
$s$ & $V_8(s)$ & $W_{3,8}(s)$\\
\midrule
$1$ &  & $1$\\
$2$ &  & $-381$\\
$3$ &  & $254$\\
$4$ &  & $14364$\\
$5$ &  & $140112$\\
$6$ &  & $92652$\\
$7$ &  & $-5759208$\\
$8$ & $-15120$ & $23402358$\\
$9$ &  & $-53013744$\\
$10$ &  & $-23615928$\\
$11$ &  & $549148320$\\
$12$ &  & $-990528000$\\
$13$ & $725760$ & $-2378577600$\\
$14$ & $-1693440$ & $11162571840$\\
$15$ & $1048320$ & $2757928320$\\
$16$ & $19187280$ & $-97616912400$\\
$17$ & $-112371840$ & $258539248800$\\
$18$ & $-330341760$ & $-530841780000$\\
$19$ & $275788800$ & $1610172244800$\\
$20$ & $26828928000$ & $-3250907019360$\\
$21$ & $-129105849600$ & $-1871831545920$\\
$22$ & $622766793600$ & $27753611901120$\\
$23$ & $-4001741210880$ & $-75242345048640$\\
$24$ & $6374120049360$ & $108380898939600$\\
$25$ & $66149567930880$ & $-23844508410240$\\
$26$ & $-382195505401920$ & $-333229454953920$\\
$27$ & $687927327333120$ & $672782910347520$\\
$28$ & $748781302096800$ & $750825744187680$\\
$29$ & $-6513829697934720$ & $-6513829697934720$\\
$30$ & $16089006700005120$ & $16089006700005120$\\
$31$ & $-23474251820557440$ & $-23474251820557440$\\
$32$ & $22569125972813280$ & $22569125972813280$\\
$33$ & $-14539554328199040$ & $-14539554328199040$\\
$34$ & $6076197124824960$ & $6076197124824960$\\
$35$ & $-1495170131212800$ & $-1495170131212800$\\
$36$ & $164920767258240$ & $164920767258240$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Small bases for every \texorpdfstring{$J$}{J}}\label{sec:allJ}
With the $3\times3$ case, Proposition~\ref{prop:small} extends to $s=3$.

\begin{corollary}\label{cor:W3}
For all $I,J\ge2$,
\[
W_{I,J}(3)=2\,\stirling{I}{2}\,\stirling{J}{3}+2\,\stirling{I}{3}\,\stirling{J}{2}-6\,\stirling{I}{3}\,\stirling{J}{3}.
\]
In particular, $W_{3,J}(3)=2\,\stirling{J}{2}=2(2^{J-1}-1)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:small}, $W_{I,J}(3)$ is determined by the $U_{\ell,m}(3)$ with $2\le\ell,m\le3$. Corollary~\ref{cor:BM} gives $U_{2,2}(3)=0$ and $U_{2,3}(3)=U_{3,2}(3)=2$, and Proposition~\ref{prop:W33} gives $6=W_{3,3}(3)=3\cdot1\cdot2+1\cdot3\cdot2+U_{3,3}(3)$, so $U_{3,3}(3)=-6$. For $I=3$, $\stirling{3}{2}=3$ and $\stirling{3}{3}=1$, and the terms in $\stirling{J}{3}$ cancel.
\end{proof}

In the same way, by~\eqref{eq:double_stirling}, $W_{3,J}(s)$ for a fixed $s$ and every $J$ is determined by the weights $W_{\ell,m}(s)$ with $\ell\le3$ and $m\le s$. The weights in Tables~\ref{tab:weights}, \ref{tab:weights36}, and~\ref{tab:weights37} therefore determine $W_{3,J}(s)$ for $s=4,\dots,7$ and all $J\ge2$: for $s=4$ by Propositions~\ref{prop:W33} and~\ref{prop:W34}, and for $s=5,6,7$ by Propositions~\ref{prop:W35}, \ref{prop:W36}, and~\ref{prop:W37}. They are
\begin{align*}
W_{3,J}(4)&=36\,\stirling{J}{3}-12\,\stirling{J}{4},\\
W_{3,J}(5)&=-60\,\stirling{J}{3}+72\,\stirling{J}{4}+72\,\stirling{J}{5},\\
W_{3,J}(6)&=26\,\stirling{J}{3}+96\,\stirling{J}{4}-360\,\stirling{J}{6},\\
W_{3,J}(7)&=-2088\,\stirling{J}{4}-2160\,\stirling{J}{5}+2160\,\stirling{J}{7}.
\end{align*}
Inverting $W_{3,J}(s)=\sum_{\ell=1}^3\sum_{m=1}^J \stirling{3}{\ell}\,\stirling{J}{m}\,U_{\ell,m}(s)$ gives $U_{3,4}(4)=6$, while $U_{3,5}(s)=0$ for $s\le6$, $U_{3,6}(s)=0$ for $s\le8$, and $U_{3,7}(s)=0$ for $s\le10$, so that, while $U_{3,3}(3)$ and $U_{3,4}(4)$ are nonzero, for $m=5,6,7$ the function $U_{3,m}(s)$ vanishes for $s\le2m-4$, well beyond the range $m>s$ required by Proposition~\ref{prop:small}. Likewise, Computation~\ref{comp:W38} gives
\[
W_{3,J}(8)=4878\,\stirling{J}{4}+14400\,\stirling{J}{5}-15120\,\stirling{J}{8}
\]
for all $J\ge2$, with $U_{3,8}(s)=0$ for $s\le12$ and $U_{3,8}(13)\neq0$.

\section{Four-level variables}\label{sec:four}
The method of Section~\ref{sec:strata} extends to $I=4$, where $M_A$ is the matroid of $J+4$ points of $\PP^3$: the coordinate points $e_1,\dots,e_4$ and the columns of $A$. Grouping equal columns as in~\eqref{eq:stirling} gives $W_{4,J}(s)=\sum_m\stirling{J}{m}\,V^{(4)}_m(s)$, where $V^{(4)}_m(s)$ is the Euler characteristic of the matrices with $m$ distinct columns and $\beta(M_A)=s$, and
\[
V^{(4)}_m(s)=\sum_{\beta(M)=s}\lambda(M)\,\chi(X(M)),
\]
the sum over the isomorphism types of simple rank-four matroids on $e_1,\dots,e_4,c_1,\dots,c_m$ in which $e_1,\dots,e_4,c_1$ is a \emph{frame} (five elements, no four on a plane) and no $c_r$ lies on a plane $e_ie_je_k$; here $X(M)$ is the realization space with the frame sent to $e_1,\dots,e_4,(1,1,1,1)^\top$. In this section \emph{lines} and \emph{planes} are the flats of rank two and three.

\subsection{Extensions and the deletion identities}
Let $N$ be a simple rank-four matroid with a frame. For $P\in X(N)$ and a point $x\in\PP^3$ not in $P$, the flats $F$ of $N$ with $x\in\operatorname{span}P(F)$ form a modular cut, containing no flat of rank at most one, and the matroid of $P\cup\{x\}$ is the single-element extension $N+_{\mathcal E}x$ by this cut~\cite[Sec.~7.2]{Oxley}. For a set $S$ of flats let $\langle S\rangle$ be the modular cut it generates, and
\[
Y_S=\{(P,x):P\in X(N),\ x\notin P,\ x\in\operatorname{span}P(F)\text{ for all }F\in S\}=\bigsqcup_{\mathcal E\supseteq\langle S\rangle}X(N+_{\mathcal E}x),
\]
over the modular cuts $\mathcal E\supseteq\langle S\rangle$ with no flat of rank at most one. Hence $\sum_{\mathcal E\supseteq\langle S\rangle}\chi(X(N+_{\mathcal E}x))=\chi(Y_S)$, which we compute from the projection $Y_S\to X(N)$; its fiber over $P$ is $\bigcap_{F\in S}\operatorname{span}P(F)$ minus the points of $P$, and the points of $P$ on this intersection are those of $\bigcap_{F\in S}F$, since the $F$ are flats.

\begin{lemma}\label{lem:r4}
For the following sets $S$, the fiber has the same Euler characteristic $c_S$ over every $P\in X(N)$, so that $\chi(Y_S)=c_S\,\chi(X(N))$:
\begin{enumerate}
\item $S=\emptyset$: $c_S=4-|N|$;
\item one plane $H$: $c_S=3-|H|$; one line $L$: $c_S=2-|L|$;
\item two planes $H_1,H_2$: $c_S=2-|H_1\cap H_2|$;
\item a plane $H$ and a line $L\not\subseteq H$: $c_S=1$ if $H\cap L=\emptyset$, and $0$ otherwise;
\item two lines $L_1,L_2$: $c_S=1$ if $L_1\cup L_2$ has rank three and $L_1\cap L_2=\emptyset$, and $0$ otherwise;
\item three planes $H_1,H_2,H_3$ such that, for some $\{i,j,k\}=\{1,2,3\}$, some element of $H_j\cap H_k$ is not in $H_i$: $c_S=1$ if $H_1\cap H_2\cap H_3=\emptyset$, and $0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
In (1) and (2) the fiber is $\PP^3$, a plane, or a line minus the points of $P$ on it. In (3) the spans are distinct planes meeting in a line, which contains exactly the points of $H_1\cap H_2$. In (4) the line $\operatorname{span}P(L)$ is not contained in the plane $\operatorname{span}P(H)$, since $L\not\subseteq H$, so they meet in one point, a point of $P$ exactly when $H\cap L\ne\emptyset$. In (5) two lines of $\PP^3$ meet if and only if they are coplanar, which is the rank condition, and then in one point, a point of $P$ exactly when $L_1\cap L_2\ne\emptyset$. In (6), if the three planes contained a common line $\ell$, then $\operatorname{span}P(H_j)\cap\operatorname{span}P(H_k)=\ell\subseteq\operatorname{span}P(H_i)$, so an element of $H_j\cap H_k$ would lie in the flat $H_i$; hence the three planes meet in exactly one point, a point of $P$ exactly when $H_1\cap H_2\cap H_3\ne\emptyset$.
\end{proof}

When three or more planes pairwise meet in the same single element, the matroid does not determine whether their spans share a line. An auxiliary plane resolves this case.

\begin{lemma}\label{lem:pencil}
Let $S=\{H_1,\dots,H_k\}$, $k\ge3$, be planes of $N$ with $H_i\cap H_j=\{p\}$ for all $i\ne j$, and let $\Pi$ be a plane of $N$ with $p\notin\Pi$. Then $\chi(Y_S)=\chi(Y_{S\cup\{\Pi\}})$.
\end{lemma}

\begin{proof}
Let $Z\subseteq X(N)$ be the set of $P$ for which the planes $\operatorname{span}P(H_i)$ contain a common line $\ell_P$, necessarily through $P(p)$. Over $P\in Z$ the fiber of $Y_S$ is $\ell_P$ minus the points of $P$ on it, which are those of $\bigcap H_i=\{p\}$, so its Euler characteristic is $1$; over $P\notin Z$ the planes meet only in $P(p)$ and the fiber is empty. Hence $\chi(Y_S)=\chi(Z)$. The projection $Y_{S\cup\{\Pi\}}\to X(N)$ is injective with image $Z$: if $P\in Z$, then $\ell_P\not\subseteq\operatorname{span}P(\Pi)$ because $p\notin\Pi$, and $w=\ell_P\cap\operatorname{span}P(\Pi)$ is not a point of $P$, since such a point would lie in all the $H_i$ and in $\Pi$; conversely, if $(P,w)\in Y_{S\cup\{\Pi\}}$, then $w\ne P(p)$ and both lie on all the planes $\operatorname{span}P(H_i)$, which therefore contain the line through them, so $P\in Z$ and $w=\ell_P\cap\operatorname{span}P(\Pi)$. So $\chi(Y_{S\cup\{\Pi\}})=\chi(Z)$.
\end{proof}

\begin{proposition}\label{prop:rec4}
Let $M$ be a simple rank-four matroid, $a$ an element outside some frame of $M$, $N=M\setminus a$, and $\mathcal C$ the modular cut of $a$, so that $M=N+_{\mathcal C}a$.
\begin{enumerate}
\item If $\mathcal C=\langle S\rangle$ for a set $S$ as in Lemma~\ref{lem:r4}, then
\[
\chi(X(M))=c_S\,\chi(X(N))-\sum_{\mathcal E\supsetneq\mathcal C}\chi(X(N+_{\mathcal E}x)).
\]
\item If $\mathcal C=\langle S\rangle$ for a set $S$ as in Lemma~\ref{lem:pencil}, and $\Pi$ is a plane of $N$ not in $\mathcal C$ that does not contain the common point $p$ of the planes in $S$, then
\[
\chi(X(M))=\sum_{\mathcal E\supseteq\langle S\cup\{\Pi\}\rangle}\chi(X(N+_{\mathcal E}x))-\sum_{\mathcal E\supsetneq\mathcal C}\chi(X(N+_{\mathcal E}x)).
\]
\end{enumerate}
Every matroid on the right other than $N$ has as many elements as $M$ and fewer bases.
\end{proposition}

\begin{proof}
The identities are Lemmas~\ref{lem:r4} and~\ref{lem:pencil} with the term $\mathcal E=\mathcal C$ moved to the left. If $\mathcal E\supsetneq\mathcal C$, some flat $F$ of $N$ with $a\notin\operatorname{cl}_M(F)$ has $x\in\operatorname{cl}(F)$ in $N+_{\mathcal E}x$, which makes dependent an independent set of at most four elements of $F\cup\{x\}$, while every dependent set of $M$ stays dependent, since a set $X\cup\{x\}$ has rank $r_N(X)$ if $\operatorname{cl}_N(X)$ is in the modular cut and $r_N(X)+1$ otherwise~\cite[Sec.~7.2]{Oxley}; so $N+_{\mathcal E}x$ has fewer bases than $M$. In (2), $\langle S\cup\{\Pi\}\rangle\supsetneq\mathcal C$ since $\Pi\notin\mathcal C$.
\end{proof}

By induction on the number of elements and then on the number of bases, Proposition~\ref{prop:rec4} expresses $\chi(X(M))$ in terms of the frame, with $\chi=1$, and the \emph{base cases}, the matroids to which neither part applies for any element outside any frame. We enumerate the single-element extensions as the linear subclasses of planes~\cite[Sec.~7.2]{Oxley}, and handle the matroids up to isomorphism.

For $m\le4$ the recursion needs $50$ base cases, one on seven elements and $49$ on eight, listed in the companion repository. We compute each exactly from a parametrization of its realization space, as in Section~\ref{sec:strata}: the frame is sent to $e_1,\dots,e_4$ and $(1,1,1,1)^\top$, and each further element is either determined, as the meet of a line through two earlier points with a plane through three or of three planes not in a pencil by the criterion of Lemma~\ref{lem:r4}(6), or placed with parameters: as $w+tp$ on the line of two planes through an earlier point $p$, with $w$ the meet of that line with a plane through three earlier points not containing~$p$; as $p+tq$ on a line; as $p+tq+ur$ on a plane, off the line $qr$; or as $p+tq+ur+vs$. Each realization arises exactly once, and $X(M)$ is defined by the nonvanishing of the $4\times4$ minors of the bases and the vanishing of those of the non-bases. The base cases need at most three parameters, and $31$ of them have $\chi=0$; the others are listed in Table~\ref{tab:base4}.

\begin{table}[htbp]
\centering\scriptsize
\caption{The base cases of the rank-four recursion with nonzero Euler characteristic, elements labeled $1,\dots,n$.}\label{tab:base4}
\begin{tabular}{rllr}
\toprule
$n$ & lines & planes & $\chi(X(M))$\\
\midrule
$7$ & -- & $1235,1267,1457,2347,2456,3567$ & $1$\\
$8$ & $167$ & $1248,1345,1367,1467,1678,2346,2378,3568,4578,12567$ & $2$\\
$8$ & -- & $1236,1257,1345,1678,2347,2458,3468,3578,4567$ & $2$\\
$8$ & -- & $1258,1267,1348,1456,2345,2378,3567,4678$ & $-3$\\
$8$ & -- & $1235,1267,1348,1456,2378,2458,3567,4678$ & $-2$\\
$8$ & -- & $1257,1268,1347,1458,2345,2367,3468,3578,4567$ & $2$\\
$8$ & -- & $1258,1267,1346,1378,1457,2347,2368,2456,3458,3567$ & $1$\\
$8$ & -- & $1256,1278,1347,1368,1458,2348,2367,2457,3456$ & $-3$\\
$8$ & -- & $1235,1267,1348,1456,1578,2347,2368,2458,3567,4678$ & $1$\\
$8$ & -- & $1235,1268,1347,1458,1567,2346,2378,2457,3568$ & $-2$\\
$8$ & -- & $1237,1258,1456,1678,2348,2467,3457,3568$ & $-2$\\
$8$ & -- & $1234,1258,1456,1678,2378,2467,3457,3568$ & $-3$\\
$8$ & -- & $1234,1258,1456,1678,2378,2457,3467,3568$ & $-2$\\
$8$ & -- & $1237,1258,1456,1678,2346,2478,3457,3568$ & $4$\\
$8$ & -- & $1237,1246,1258,1478,1567,2348,2356,3467,3578,4568$ & $-2$\\
$8$ & -- & $1236,1245,1278,1348,1467,1568,2347,2358,2567,3456,3678,4578$ & $1$\\
$8$ & -- & $1236,1245,1467,1568,2347,2358,2468,2567,3456,4578$ & $1$\\
$8$ & -- & $1238,1257,1458,1678,2345,2367,3468,4567$ & $4$\\
$8$ & -- & $1237,1258,1356,1678,2345,2478,3467,4568$ & $4$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The \texorpdfstring{$4\times4$}{4x4} case}

\begin{proposition}\label{prop:W44}
The weights $W_{4,4}(s)$ are those of Table~\ref{tab:weights44}; they are nonzero exactly for $1\le s\le20$. Consequently, for all $K\ge2$,
\[
\mldeg(\mathcal M_{4,4,K})=-\sum_{s=1}^{20}W_{4,4}(s)\,s^K;
\]
in particular $\mldeg(\mathcal M_{4,4,4})=21353871$, and $\mldeg(X(4,8))=5211816$.
\end{proposition}

\begin{proof}
The recursion of Proposition~\ref{prop:rec4}, with the base cases computed as above, gives $\chi(X(M))$ for all the matroids in $V^{(4)}_m$, $m\le4$. Summing gives $V^{(4)}_m$, and the Stirling sum gives $W_{4,4}$; the sign is $(-1)^{(4-1)(4-1)}=-1$, and the last assertion is Proposition~\ref{prop:leading}.
\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{The weights $V^{(4)}_4(s)$ of four distinct columns and $W_{4,4}(s)$, with $V^{(4)}_1=\{1{:}1\}$, $V^{(4)}_2=\{2{:}{-7},\allowbreak\ 3{:}12,\allowbreak\ 4{:}{-6}\}$, and $V^{(4)}_3=\{3{:}{-22},\allowbreak\ 4{:}222,\allowbreak\ 5{:}{-288},\allowbreak\ 6{:}252,\allowbreak\ 7{:}{-2088},\allowbreak\ 8{:}4878,\allowbreak\ 9{:}{-4224},\allowbreak\ 10{:}1272\}$.}\label{tab:weights44}
\begin{tabular}{rrr}
\toprule
$s$ & $V^{(4)}_4(s)$ & $W_{4,4}(s)$\\
\midrule
$1$ &  & $1$\\
$2$ &  & $-49$\\
$3$ &  & $-48$\\
$4$ & $-78$ & $1212$\\
$5$ & $528$ & $-1200$\\
$6$ & $1152$ & $2664$\\
$7$ & $-10224$ & $-22752$\\
$8$ & $24378$ & $53646$\\
$9$ & $-28800$ & $-54144$\\
$10$ & $-17592$ & $-9960$\\
$11$ & $-85176$ & $-85176$\\
$12$ & $197352$ & $197352$\\
$13$ & $1878600$ & $1878600$\\
$14$ & $-8915640$ & $-8915640$\\
$15$ & $24257232$ & $24257232$\\
$16$ & $-50100306$ & $-50100306$\\
$17$ & $70319520$ & $70319520$\\
$18$ & $-59692752$ & $-59692752$\\
$19$ & $27383616$ & $27383616$\\
$20$ & $-5211816$ & $-5211816$\\
\bottomrule
\end{tabular}
\end{table}

The values of $\mldeg(\mathcal M_{4,4,K})$ for $K=2,\dots,7$ are listed in Table~\ref{tab:values}. They pass the following checks. The same computation gives $W_{4,2}=W_{2,4}$ and $W_{4,3}=W_{3,4}$ exactly, as the symmetry of the model requires; the second tests every part of the method against the weights of Proposition~\ref{prop:W34}, which were obtained differently. The sum of the weights is $0$, the Euler characteristic of $T_{4,4}$, and for $K=1,2,3$ the formula gives $1$, $675$, and $172951$, the maximum likelihood degrees of the saturated model, the $2\times4\times4$ model (Corollary~\ref{cor:BM}), and the $3\times4\times4$ model. The weights $W_{4,4}(2)=-49$ and $W_{4,4}(3)=-48$ agree with Proposition~\ref{prop:small} and Corollary~\ref{cor:W3}. Each base case was also computed from a second parametrization, with a different frame, and the point counts of the base cases over finite fields give the same Euler characteristics (Appendix~\ref{app:counts}).

\emph{Comparison with~\cite{ABFKST}.} Agostini et al.\ also computed the maximum likelihood degrees of the strata of eight points in $\PP^3$~\cite{ABFKSTdata}, and for $X(4,8)$ obtained the value $5211816$ numerically, with the certified lower bound $5211598$~\cite[Sec.~6]{ABFKST}; Proposition~\ref{prop:W44} confirms their value. Smoothness of these strata is asserted in~\cite[Thm.*~4.2]{ABFKST} on the basis of a computation that is not fully certified, and we know of no proof, so the following comparison assumes it; for all $526$ strata of eight points in $\PP^3$ with a frame in~\cite{ABFKSTdata}, $|\chi(X(M))|$ equals the listed maximum likelihood degree whenever that is nonzero. The database lists degree $0$ for seven of them, matroids 73, 96, 107, 112, 278, 421, and 496, for which $\chi(X(M))$ is $-2$, $-3$, $136$, $240$, $72$, $-2$, and $-1$, in agreement with their point counts.

\subsection{The \texorpdfstring{$4\times5$}{4x5} case}\label{sec:45}
For $m=5$ the recursion of Proposition~\ref{prop:rec4} needs $46737$ base cases: the $50$ of Section~\ref{sec:four} and $46687$ on nine elements. We computed the Euler characteristics of all but $5868$ of them in exact arithmetic from parametrizations, as above, and evaluated the remaining $5868$ by counting critical points as in Section~\ref{sec:38}, using the irreducible factors of the nonvanishing $4\times4$ minors. After splitting recursively along common factors or linear parameters as needed, we counted zero-dimensional pieces directly and treated open pieces as smooth; for each hypersurface piece defined by a single squarefree polynomial $f$, we checked smoothness by verifying with msolve over $\mathbb Q$ that $\{f=0,\nabla f=0,U\neq0\}$ is empty, where $U$ is the product of the nonvanishing factors. The Euler characteristic of $X(M)$ is the sum over the pieces, each with its own sign $(-1)^{\dim}$. Each count was repeated with different exponents and modulo a second prime, with the same result.

\begin{computation}\label{comp:W45}
The weights $W_{4,5}(s)$ are those of Table~\ref{tab:weights45}; they are nonzero exactly for $1\le s\le35$. Consequently, for all $K\ge2$,
\[
\mldeg(\mathcal M_{4,5,K})=\sum_{s=1}^{35}W_{4,5}(s)\,s^K;
\]
in particular $\mldeg(\mathcal M_{4,5,5})=431957838091$. The maximum likelihood degree of $X(4,9)$ is $350488832544$.
\end{computation}

The unproved steps are those of Computation~\ref{comp:W38}, together with the smoothness checks (whose msolve outputs over $\mathbb Q$ are not independently certified). Given these, the recursion of Proposition~\ref{prop:rec4} determines $\chi(X(M))$ for all the matroids in $V^{(4)}_m$, $m\le5$; summing yields $V^{(4)}_5$, and the Stirling sum gives $W_{4,5}$. The sign is $(-1)^{(4-1)(5-1)}=1$, and the last assertion is Proposition~\ref{prop:leading}.

The values pass the following checks. The same recursion for $m\le4$ recovers the weights $V^{(4)}_m$ and $W_{4,4}$ of Proposition~\ref{prop:W44}. The sum of $V^{(4)}_5(s)$ is $4!$, the Euler characteristic of the space of four distinct points of $(\Cs)^3\setminus\{\one\}$, and $V^{(4)}_5(s)=0$ for $s<5$. For $K=1,\dots,4$ the formula gives $1$, $3451$, $3797491$, and $1705024111$, the maximum likelihood degrees of the saturated model and of the $2\times4\times5$, $3\times4\times5$, and $4\times4\times5$ models. Moreover, $W_{4,5}(2)$, $W_{4,5}(3)$, and $W_{4,5}(4)$ agree with Proposition~\ref{prop:small} and Corollaries~\ref{cor:W3} and~\ref{cor:W4}. The critical-point counts agree with the exact Euler characteristics on those base cases for which both were computed. On a sample of base cases, the exact values also match critical-point counts on an alternative model of the realization space in which every element outside a frame has its own coordinates. As in Section~\ref{sec:37}, the checks from symmetry do not test the Euler characteristics of the base cases on nine elements.

\begin{table}[htbp]
\centering
\small
\caption{The weights $V^{(4)}_5(s)$ of five distinct columns and $W_{4,5}(s)$ of Computation~\ref{comp:W45}.}\label{tab:weights45}
\begin{tabular}{rrr}
\toprule
$s$ & $V^{(4)}_5(s)$ & $W_{4,5}(s)$\\
\midrule
$1$ &  & $1$\\
$2$ &  & $-105$\\
$3$ &  & $-370$\\
$4$ &  & $4680$\\
$5$ & $168$ & $-1752$\\
$6$ & $720$ & $18540$\\
$7$ & $-11520$ & $-165960$\\
$8$ & $84960$ & $450690$\\
$9$ & $-277080$ & $-670680$\\
$10$ & $-79200$ & $-223320$\\
$11$ & $2918040$ & $2066280$\\
$12$ & $-7639560$ & $-5666040$\\
$13$ & $8417880$ & $27203880$\\
$14$ & $-5434680$ & $-94591080$\\
$15$ & $4876272$ & $247448592$\\
$16$ & $-9126000$ & $-510129060$\\
$17$ & $-12988080$ & $690207120$\\
$18$ & $143104320$ & $-453823200$\\
$19$ & $-368690040$ & $-94853880$\\
$20$ & $775636200$ & $723518040$\\
$21$ & $-1152944160$ & $-1152944160$\\
$22$ & $-3359100600$ & $-3359100600$\\
$23$ & $31081041360$ & $31081041360$\\
$24$ & $-111726316080$ & $-111726316080$\\
$25$ & $294773644080$ & $294773644080$\\
$26$ & $-845989955760$ & $-845989955760$\\
$27$ & $2674396392960$ & $2674396392960$\\
$28$ & $-7296236904960$ & $-7296236904960$\\
$29$ & $15198184812960$ & $15198184812960$\\
$30$ & $-23215378158720$ & $-23215378158720$\\
$31$ & $25332040555920$ & $25332040555920$\\
$32$ & $-19095577292160$ & $-19095577292160$\\
$33$ & $9411097004640$ & $9411097004640$\\
$34$ & $-2723172404400$ & $-2723172404400$\\
$35$ & $350488832544$ & $350488832544$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Small bases}\label{sec:small4}
With $W_{4,4}$, the weights of base $4$ are known in every format.

\begin{corollary}\label{cor:W4}
$U_{4,4}(4)=-72$, and for all $I,J\ge2$,
\[
\begin{aligned}
W_{I,J}(4)={}&36\,\stirling{I}{3}\,\stirling{J}{3}-6\bigl(\stirling{I}{2}\,\stirling{J}{4}+\stirling{I}{4}\,\stirling{J}{2}\bigr)\\
&+6\bigl(\stirling{I}{3}\,\stirling{J}{4}+\stirling{I}{4}\,\stirling{J}{3}\bigr)-72\,\stirling{I}{4}\,\stirling{J}{4}.
\end{aligned}
\]
\end{corollary}

\begin{proof}
By~\eqref{eq:double_stirling}, $W_{I,J}(4)$ is determined by the $U_{\ell,m}(4)$ with $\ell,m\le4$. Of these, $U_{\ell,m}(4)=0$ if $\ell$ or $m$ is $1$, $U_{2,2}(4)=U_{2,3}(4)=0$ and $U_{2,4}(4)=-6$ by Corollary~\ref{cor:BM}, and $U_{3,3}(4)=36$ and $U_{3,4}(4)=6$ by Section~\ref{sec:allJ}, with $U_{\ell,m}=U_{m,\ell}$ by Proposition~\ref{prop:small}. Then $1212=W_{4,4}(4)=2\cdot7\cdot(-6)+36\cdot6^2+2\cdot6\cdot6+U_{4,4}(4)$ gives $U_{4,4}(4)=-72$.
\end{proof}

Computation~\ref{comp:W45} determines the weights of base $5$ up to a single term. By~\eqref{eq:double_stirling}, $W_{I,J}(5)$ depends only on the coefficients $U_{\ell,m}(5)$ with $\ell,m\le5$. Of these, $U_{2,m}(5)=24$ for $m=5$ and $0$ otherwise by Corollary~\ref{cor:BM}; $U_{3,3}(5)=-60$, $U_{3,4}(5)=72$, and $U_{3,5}(5)=0$ by Section~\ref{sec:allJ}; $U_{4,4}(5)=96$ by Proposition~\ref{prop:W44}; and $U_{4,5}(5)=0$ by Computation~\ref{comp:W45}. Hence
\[
\begin{aligned}
W_{I,J}(5)={}&24\bigl(\stirling{I}{2}\,\stirling{J}{5}+\stirling{I}{5}\,\stirling{J}{2}\bigr)-60\,\stirling{I}{3}\,\stirling{J}{3}+72\bigl(\stirling{I}{3}\,\stirling{J}{4}+\stirling{I}{4}\,\stirling{J}{3}\bigr)\\
&+96\,\stirling{I}{4}\,\stirling{J}{4}+U_{5,5}(5)\,\stirling{I}{5}\,\stirling{J}{5},
\end{aligned}
\]
where only $U_{5,5}(5)$ remains unknown.

\section{Conjectures and open questions}\label{sec:open}

The leading coefficient $\mldeg(X(I,I+J))$ and the arithmetic of the base cases in Appendix~\ref{app:bases3} suggest that the weights $W_{I,J}(s)$ have no elementary closed form in general. The computed weights suggest the following structural properties across all $I,J\ge2$:

\begin{conjecture}\label{conj:weights}
For all $I,J\ge2$:
\begin{enumerate}
\item[(a)] \textup{(Full support.)} Every integer $1\le s\le\binom{I+J-2}{I-1}$ occurs with nonzero weight $W_{I,J}(s)\neq0$.
\item[(b)] \textup{(Lower bound for three rows.)} Every $A\in T_{3,m}^{\circ\circ}$ with $m\ge5$ satisfies $\beta(M_A)\ge 2m-3$. In particular $U_{3,m}(s)=0$ whenever $m\ge5$ and $s<2m-3$, so that, apart from the term $3\,U_{2,s}(s)\,\stirling{J}{s}$, the weight $W_{3,J}(s)$ involves only the $\stirling{J}{m}$ with $m\le\max\bigl(4,\lfloor(s+3)/2\rfloor\bigr)$.
\item[(c)] \textup{(Signs near the top.)} With $s_{\max}=\binom{I+J-2}{I-1}$, the weight $W_{I,J}(s_{\max}-d)$ has sign $(-1)^{(I-1)(J-1)+d}$ for $0\le d\le\min(2,s_{\max}-1)$; equivalently, the coefficients of $s_{\max}^K$, $(s_{\max}-1)^K$, and $(s_{\max}-2)^K$ in $\mldeg(\mathcal M_{I,J,K})$ are positive, negative, and positive, for those of these bases that are at least~$1$.
\end{enumerate}
\end{conjecture}

Part~(a) holds for $I=2$, by the formula for $W_{2,J}$ above, for $I=3$ and $J\le7$, by Tables~\ref{tab:weights}, \ref{tab:weights36}, and~\ref{tab:weights37}, and for $I=J=4$, by Table~\ref{tab:weights44}; the weights of Computations~\ref{comp:W38} and~\ref{comp:W45} satisfy it as well. The vanishing in part~(b) agrees with $U_{3,5}(s)=0$ for $s\le6$, $U_{3,6}(s)=0$ for $s\le8$, and $U_{3,7}(s)=0$ for $s\le10$ (Section~\ref{sec:allJ}), which are the cases $m=5,6,7$ of the bound, and computationally with $U_{3,8}(s)=0$ for $s\le12$. By contrast, $U_{3,5}(7)$, $U_{3,6}(9)$, $U_{3,7}(11)$, and $U_{3,8}(13)$ are nonzero. Note that a vanishing Euler characteristic does not by itself show that the strata are empty, and that the bound fails for $m=4$ since $U_{3,4}(4)=6\neq0$. For $I=3$ and $m$ columns not all on a line through $(1,1,1)^\top$ and some $e_i$, the bound $2m-3$ corresponds via~\eqref{eq:beta3} to placing $m-1$ columns on one such line and the last column on two three-point lines. Part~(c) holds for $I=2$ and every $d$, by the formula for $W_{2,J}$, for $I=3$ and $J\le7$, and for $I=J=4$. For $I=3$ and $J=4,5,6,7$ the alternation persists up to $d=6,4,6,7$, and for $I=J=4$ up to $d=7$; in Computations~\ref{comp:W38} and~\ref{comp:W45} it persists up to $d=8$ and $d=13$. For $J=3$ the alternation fails at $d=3$, and in the interior of $[1,s_{\max}]$ the signs do not alternate in general.

Beyond the formats treated here, the weights are known only at the two ends of the range: the largest base by Proposition~\ref{prop:leading}, whenever $\mldeg(X(I,I+J))$ is known, and the bases $s\le4$ in every format by Proposition~\ref{prop:small} and Corollaries~\ref{cor:W3} and~\ref{cor:W4}. For $3\times8$ and $4\times5$ matrices, Computations~\ref{comp:W38} and~\ref{comp:W45} give all the weights, without proof. The next formats, $3\times9$, $4\times6$, and $5\times5$, lead to matroids on twelve elements in the plane, ten in $\PP^3$, and ten in $\PP^4$. Given Computation~\ref{comp:W45}, determining the weights of base $5$ in every format would require only $U_{5,5}(5)$.

\section*{Acknowledgments}

The author expresses gratitude for the contributions of Claude Opus 5.5.

\appendix
\section{Point counts}\label{app:counts}

Counting points over finite fields gives a route to the Euler characteristics that is independent of the exact computations above, though it does not give a proof: if the number of points over $\mathbb F_q$ of a variety defined over $\mathbb Z$ is a polynomial $P(q)$ for all $q$, then its Euler characteristic is $P(1)$, by a theorem of Katz~\cite[Thm.~6.1.2.3; see Thm.~2.1.8]{HRV}, but the counts can be computed only for finitely many fields.

\subsection{The \texorpdfstring{$3\times4$}{3x4} weights}
For $s=1,\dots,10$ let $N_s(q)$ be the number of $A\in T_{3,4}(\mathbb F_q)$ with $\beta(M_A)=s$, where $M_A$ is the matroid of the columns of $[\Id_3\mid A]$ over $\mathbb F_q$, with $\beta$ computed from the ranks of submatrices. Table~\ref{tab:counts} lists, for each $s$, the polynomial of degree at most $6$ that agrees with $N_s(q)$ for $q=7$, $11$, $13$, $17$, $19$, $23$, $29$, $31$, and $37$, and its value at $q=1$, which is the weight $W_{3,4}(s)$ of Proposition~\ref{prop:W34}. As they must, the polynomials sum to $(q-1)^6$, the number of points of $T_{3,4}(\mathbb F_q)$. The numbers of points for $4\times3$ matrices coincide with those for $3\times4$ matrices at every prime listed, so that $W_{4,3}=W_{3,4}$, as the remark following Corollary~\ref{cor:sym} requires.

\begin{table}[htbp]
\centering
\caption{The numbers of points $N_s(q)$ of the strata $\{A\in T_{3,4}:\beta(M_A)=s\}$ for the primes listed, as polynomials in $q$, and their values at $q=1$.}\label{tab:counts}
\begin{tabular}{rlr}
\toprule
$s$ & $N_s(q)$ & value at $q=1$\\
\midrule
$1$ & $1$ & $1$\\
$2$ & $21(q-2)$ & $-21$\\
$3$ & $(q-2)(25q-39)$ & $14$\\
$4$ & $3(q^3+27q^2-154q+194)$ & $204$\\
$5$ & $12(q-3)(5q^2-24q+31)$ & $-288$\\
$6$ & $6(q-3)(q^3+q^2-8q-15)$ & $252$\\
$7$ & $(q-3)(13q^3+121q^2-1282q+2192)$ & $-2088$\\
$8$ & $9(q-3)(15q^3-178q^2+674q-782)$ & $4878$\\
$9$ & $22(q-3)(q-5)(q^3-13q^2+54q-66)$ & $-4224$\\
$10$ & $(q-3)(q-5)(q^4-20q^3+148q^2-468q+498)$ & $1272$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The \texorpdfstring{$3\times5$}{3x5} weights}
Let $\rho(q)$ be the number of roots of $x^2+x+1$ in $\mathbb F_q$, which is $2$, $0$, or $1$ according as $q\equiv1$, $2$, or $0\pmod 3$. For each $s$, the number of points over $\mathbb F_q$ of $\{A\in T_{3,5}:\beta(M_A)=s\}$, with $\beta(M_A)$ computed from the ranks of submatrices over $\mathbb F_q$, equals $P_s(q)+c_s\,\rho(q)$, with $P_s\in\mathbb Z[q]$ of degree at most $8$ and $c_s\in\mathbb Z$ listed in Table~\ref{tab:counts35}, for every odd prime power $q\le31$ and for $q=37$. The ten fields of characteristic at least $5$ with $q\le31$ determine $P_s$ and $c_s$, and the three fields of characteristic $3$ and the field with $37$ elements agree with them; the polynomials sum to $(q-1)^8$, the constants sum to $0$, and $c_s=0$ for $s\le7$. Every finite field receiving a homomorphism from $\mathbb Z[\omega,1/3]$, for a primitive cube root of unity $\omega$, has $q\equiv1\pmod3$, where the count is $P_s(q)+2c_s$; if this holds for all sufficiently large such fields, Katz's theorem, applied over $\mathbb Z[\omega,1/N]$ for a suitable $N$, gives $W_{3,5}(s)=P_s(1)+2c_s$. These are the weights of Proposition~\ref{prop:W35}. The symmetry checks of Section~\ref{sec:35} hold with $c_s$ replaced by any multiple of it, since $\sum_sc_ss^K=0$ for $K\le4$; the leading coefficient $188112=\mldeg(X(3,8))$ is the one that tests the factor $2$.

The term $c_s\,\rho(q)$ comes from configurations of the following kind. Write the columns of $A$ as $u,c_2,\dots,c_5$. Among the matroids with $\beta=8$ are those with seven three-point lines that, together with the noncollinear triple $\{e_1,e_2,e_3\}$, form the incidence structure of the M\"obius--Kantor configuration $(8_3)$~\cite{Grunbaum}. For the one with lines $e_1uc_4$, $e_1c_3c_5$, $e_2c_2c_5$, $e_2c_3c_4$, $e_3uc_5$, $e_3c_2c_4$, and $uc_2c_3$, the matrices are given by $c_2=(1,a,b)^\top$, $c_3=(1,a/b,a)^\top$, $c_4=(1,a,a)^\top$, and $c_5=(1,1,b)^\top$, with $(a,b)$ on the cubic $b^2+(a^2-3a)b+a=0$. This curve is rational, and its only singular point is $(1,1)$, where all columns coincide; there its tangent cone is $x^2-xy+y^2=0$ in the coordinates $x=a-1$, $y=b-1$, so that the singular point is a node over $\C$ (a cusp in characteristic $3$) and has $\rho(q)$ preimages over $\mathbb F_q$ in the normalization. The stratum is the normalization $\PP^1$ with these preimages and three further rational points removed, so it has $q-2-\rho(q)$ points over $\mathbb F_q$. There are $120$ such labeled matroids, and for the fields computed each of their strata has $q-2-\rho(q)$ points, which accounts for $c_8=-120$.

\begin{table}[htbp]
\centering
\footnotesize
\caption{The polynomials $P_s(q)$ and constants $c_s$ for the strata $\{A\in T_{3,5}:\beta(M_A)=s\}$, and the weights $W_{3,5}(s)=P_s(1)+2c_s$.}\label{tab:counts35}
\begin{tabular}{rlrr}
\toprule
$s$ & $P_s(q)$ & $c_s$ & $W_{3,5}(s)$\\
\midrule
$1$ & $1$ & $0$ & $1$\\
$2$ & $45(q-2)$ & $0$ & $-45$\\
$3$ & $30(q-2)(3q-4)$ & $0$ & $30$\\
$4$ & $30(q^3+6q^2-49q+68)$ & $0$ & $780$\\
$5$ & $(q-3)(3q^3+217q^2-666q+800)$ & $0$ & $-708$\\
$6$ & $5(q-3)(5q^3+89q^2-369q+114)$ & $0$ & $1610$\\
$7$ & $10(q-3)(13q^3+139q^2-1372q+2372)$ & $0$ & $-23040$\\
$8$ & $30(49q^4-713q^3+3890q^2-9306q+8194)$ & $-120$ & $63180$\\
$9$ & $2(118q^5-2425q^4+21950q^3-100625q^2+222282q-186720)$ & $1200$ & $-88440$\\
$10$ & $10(q^6-28q^5+611q^4-5696q^3+23382q^2-41172q+23958)$ & $-5040$ & $480$\\
$11$ & $60(10q^5-93q^4-265q^3+5496q^2-19996q+22592)$ & $11400$ & $487440$\\
$12$ & $5(q-5)(7q^5+444q^4-9700q^3+68193q^2-197430q+201288)$ & $-15000$ & $-1286040$\\
$13$ & $60(q-5)(9q^5-232q^4+2343q^3-11452q^2+26678q-23526)$ & $11520$ & $1506240$\\
$14$ & $40(q-5)(q^6-34q^5+476q^4-3485q^3+13914q^2-28296q+22674)$ & $-4800$ & $-849600$\\
$15$ & $(q-5)(q^7-43q^6+788q^5-7937q^4+47097q^3-162834q^2+299280q-222960)$ & $840$ & $188112$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The rank-three base cases}\label{app:bases3}
We checked the Euler characteristic of each base case of Section~\ref{sec:strata} by counting the points of $X(M)$ over $\mathbb F_p$ for all primes $7\le p\le500$ ($p\le293$ for the twelve base cases of Table~\ref{tab:base}; for the three-parameter cases, $p\le379$ for one case and $p\le401$--$499$ for the others) with a program that uses only the lines of $M$, by backtracking over the points of $\PP^2(\mathbb F_p)$. For the twelve base cases of Table~\ref{tab:base} and $114$ of the $151$ on ten elements, the counts agree for each residue class of $p$ modulo some $N\le15$ with a polynomial of degree at most the dimension, and the value at $1$ of the polynomial for $p\equiv1\pmod N$ is $\chi(X(M))$, as Katz's theorem predicts if the counts are quasi-polynomial for all primes. The remaining $37$ have counts that are not quasi-polynomial in $p$, and we read off $\chi(X(M))$ in each case from the structure of the counts. Eleven are finite sets defined over non-abelian number fields, for which $\chi(X(M))$ is the maximal count. Ten are curves of genus zero and eleven are curves of genus one, with counts $p-B(\mathrm{Frob}_p)$ and $p-a_p-B(\mathrm{Frob}_p)$, where $a_p$ is the trace of Frobenius of an elliptic curve, computed from an explicit model, and $B$ is a virtual character of the Galois group of a number field, coming from the points at infinity and the singular points, so that $\chi(X(M))=1-B(1)$ or $-1-B(1)$; we found $B(1)$ as the maximal value of $p-N_p$ or $p-a_p-N_p$ over the primes counted, where $N_p$ is the count, and for one of the curves of genus zero as the maximal value of $p^r-N_{p^r}$ for the counts $N_{p^r}$ over $\mathbb F_{p^r}$, $r\le4$, $p\le31$. One is a surface whose counts $p^2-10p+R(\mathrm{Frob}_p)$ involve a Galois character $R$, with $R(1)=37$ found over $\mathbb F_{p^2}$. The last four are surfaces whose counts are $p^2-10p+c_0(\mathrm{Frob}_p)+b_p$, where $b_p$ vanishes for the primes inert in $\mathbb Q(\sqrt{-D})$, for $D=11,7,2,7$ respectively, and for the others equals $\pm(a^2-Db^2)/2$ for the representation $4p=a^2+Db^2$, $b>0$, as for the coefficients of a modular form of weight three with complex multiplication by $\mathbb Q(\sqrt{-D})$; with $c_0$ taking the values it takes at the inert primes, this accounts for every prime counted, and the transcendental part of the cohomology contributes $2$ to $\chi(X(M))=1-10+c_0(1)+2$. In every case the value obtained from the counts is the exact value. These determinations are not proofs, since they use finitely many primes and identify the Galois characters at the identity by their extreme values, but they are independent of the exact computation.

\subsection{The rank-four base cases}
For the $50$ base cases of Section~\ref{sec:four} we counted the points of $X(M)$ over $\mathbb F_p$ for all primes $7\le p\le200$, using only $M$: the frame is fixed, each further element ranges over the $\mathbb F_p$-points of the linear space cut out by the planes of $M$ through it that contain three placed elements (and the planes through a line of $M$ with two placed elements and a further placed element), and a configuration is accepted when exactly the non-bases of $M$ have vanishing determinant. For every base case the counts agree, on each residue class of $p$ modulo $N$, with a polynomial (for $N=1$ in $45$ cases, $N=3$ in four, and $N=5$ in one), and the value at $1$ of the polynomial for $p\equiv1\pmod N$ is the Euler characteristic of Section~\ref{sec:four}. The seven strata of eight points in $\PP^3$ listed with degree $0$ in~\cite{ABFKSTdata} have counts, for $7\le p\le140$, that are likewise quasi-polynomial, with values at $1$ equal to $-2$, $-3$, $136$, $240$, $72$, $-2$, and $-1$.

\end{document}